\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{geometry}
\usepackage{graphicx}

\newtheorem{definition}{Definition}[section]
\newtheorem{proposition}[definition]{Proposition}
\newtheorem{lemma}[definition]{Lemma}
\newtheorem{theorem}[definition]{Theorem}
\newtheorem{corollary}[definition]{Corollary}
\newtheorem{conjecture}[definition]{Conjecture}

\title{$k$-Order Random Graphs: Interactions among Edge Subsets via M\"obius Inversion and Symmetry Orbits}
\author{Giovanni Rossi\\ Independent researcher, Italy\thanks{Email: \texttt{roxyjean@gmail.com}. ORCID: \texttt{0000-0001-5215-4325}.}}
\date{Version 1, December 2026}

\begin{document}

\maketitle
\begin{abstract}
We introduce a rigorous algebraic framework for modeling higher-order dependencies in random graphs, canonically embedding classical models into a cooperative field over the edge-space Boolean lattice $2^{E^*}$. Under this formulation, classical Erd\H{o}s--R\'enyi models emerge exactly as the $k=1$ case, in which edges are independent. By characterizing random graph models via set functions on $2^{E^*}$ and restricting the support of their M\"obius inversion to subsets of cardinality at most $k$, we define $k$-order random graphs. A general $k$-order model has $\Theta(n^{2k})$ parameters instead of $2^{\binom{n}{2}}-1$. Under vertex-permutation symmetry its parameters are indexed by the graphs with at most $k$ edges and no isolated vertices, a number that does not grow with $n$ ($3$ for $k=2$, $8$ for $k=3$), and under full edge-exchangeability only $k$ parameters remain. Furthermore, we construct multilinear extensions over the edge-probability hypercube $[0, 1]^{E^*}$, derive closed forms for the Shapley value of each edge, and show that edge-exchangeable $k$-order random graphs are exact mixtures of classical $G(n,M)$ models, which determines their giant component, degree variance and density transitions. The exact finite results are formally verified in the Lean proof assistant, and the computations are certified by exact-arithmetic scripts; both are archived with a DOI.
\end{abstract}

\noindent \textbf{Keywords:} $k$-order random graphs, Gibbs measures, Boolean lattice, M\"obius inversion, symmetry orbits, Shapley value, mixtures of $G(n,M)$, FKG inequality, formal verification.

\vspace{0.5em}
\noindent \textbf{MSC (2020):} Primary 05C80; Secondary 06A07, 91A12, 05E25.

\vspace{0.5em}
\noindent \copyright\ 2026 Giovanni Rossi. This work is licensed under the Creative Commons Attribution 4.0 International License (CC BY 4.0).

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%                                              SECTION 1 : INTRODUCTION AND MOTIVATION
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\section{Introduction and Motivation}
\label{sec:intro}
Classical random graph theory, anchored predominantly by the Erd\H{o}s--R\'enyi $G(n,p)$ model \cite{erdos1959} and its subsequent extensions in probabilistic combinatorics \cite{bollobas2001}, relies fundamentally on the axiom of edge independence. Edge independence is mathematically convenient, but many real networks show dependencies among groups of edges, such as triangle closure, that independent edges cannot express. In complex multi-agent systems, infrastructure networks, and decentralized protocols—ranging from shared physical bottlenecks to collective asset distribution—this assumption of uncoupled randomness frequently breaks down. Real-world structural networks exhibit rich multi-way dependencies and cooperative edge clusters that cannot be captured by independent random variables.

Every random graph on $n$ labelled vertices that gives positive probability to each subgraph can be written as a Gibbs measure $\mathbb{P}(S) = \exp(-f(S))/Z$ for exactly one set function $f$ on edge subsets with $f(\emptyset) = 0$ (Section~\ref{sec:gibbs_definition}). M\"obius inversion writes $f$ as a sum $f(S) = \sum_{T \subseteq S} \mu(T)$ of interaction terms, one for each edge subset $T$. The coefficients $\mu(T)$ are therefore coordinates for all such random graphs, and the natural measure of complexity is the \emph{order} of $f$: the largest $|T|$ with $\mu(T) \neq 0$, which is also the degree of its multilinear extension. In these coordinates, the Erd\H{o}s--R\'enyi model $G(n,p)$ is the simplest case in two independent senses. It is \emph{additive}: $f(S) = \theta|S|$ has order $1$, and edge independence is exactly additivity (Proposition~\ref{prop:er_baseline}). And it is \emph{symmetric}: $f$ is invariant under every permutation of the edges, so a single parameter remains. $k$-order random graphs relax additivity in a controlled way, by allowing interactions among at most $k$ edges. Symmetry under relabelling the vertices then sorts the interaction coefficients by the shape of the subgraph they belong to. For example, at order $3$ a triangle, a $3$-star and a $3$-edge path carry separate coefficients. The resulting hierarchy $k = 1, 2, 3, \dots$ starts from Erd\H{o}s--R\'enyi and, at $k = \binom{n}{2}$, exhausts all random graphs with full support.

Traditional attempts to model higher-order dependencies typically rely on vertex-based hypergraphs or simplicial complexes \cite{battiston2020,giusti2016}. However, grouping arbitrary subsets of vertices as hyperedges introduces heavy combinatorial friction \cite{bianconi2021} and obscures the geometry of pairwise relationships. This structural limitation echoes foundational developments in combinatorial lattice theory established by Rota \cite{rota1964}, where partially ordered sets and finite Boolean algebras were studied through the rigorous lens of M\"obius inversion rather than unstructured hypergraph heuristics.

In this work, we present a conceptual and structural shift: moving the carrier space of higher-order interactions entirely onto the complete edge set $E^* = \binom{V}{2}$ of $K_n$. Leveraging lattice-theoretic set functions and bounded M\"obius support over the finite Boolean lattice $2^{E^*}$, we construct a rigorous algebraic framework in which a random graph is the Gibbs measure $\mathbb{P}(S) \propto \exp(-f(S))$ of a set function $f$, and classical independent-edge models emerge exactly as the $k=1$ case \cite{rossi2019}.

Furthermore, we address the classical computational barrier of cooperative game theory, where calculating marginal contributions via Shapley values \cite{shapley1953} is exponentially hard in general, by constructing continuous multilinear extensions over the edge-probability hypercube $[0, 1]^{E^*}$. Bounding the M\"obius support to order $k$ reduces the parameter count from $2^{\binom{n}{2}}-1$ to $\Theta(n^{2k})$, and vertex-permutation symmetry reduces it further to a number that does not depend on $n$, unlocking polynomial-time evaluation of Shapley values and an exact description of percolation in the edge-exchangeable case.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%                                      SUB  SECTION 1.1 : STRUCTURAL PARADIGM COMPARISON
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\subsection{Structural Paradigm Comparison}
\label{sec:paradigm_comparison}

To situate $k$-order dependent random graphs within the broader landscape of higher-order network theory, we contrast our edge-centric Boolean lattice formulation against existing frameworks: classical Erd\H{o}s--R\'enyi models \cite{erdos1959}, simplicial complexes and hypergraphs \cite{battiston2020, bianconi2021}, and Exponential Random Graph Models (ERGMs).

\begin{table}[h!]
\centering
\small
\setlength{\tabcolsep}{4.5pt}
\caption{Comparative taxonomy of structural interaction paradigms in random graph theory.}
\label{tab:paradigm_comparison}
\begin{tabular}{lcccc}
\hline
\textbf{Paradigm} & \textbf{Carrier Space} & \textbf{Param. Dim.} & \textbf{Local Topology} & \textbf{Shapley Cost} \\
\hline
Erd\H{o}s--R\'enyi $G(n,p)$ & $2^{E^*}$ & $1$ & Degenerate ($k=1$) & $\mathcal{O}(1)$ \\
Simplicial Complexes & $2^V$ & $\mathcal{O}(n^k)$ & Rigid Geometry & --- \\
ERGMs & Graph Features & $\mathcal{O}(\text{statistics})$ & Statistic-Dependent & --- \\
\textbf{$k$-Order Model} & $2^{E^*}$ & $\mathcal{O}_k(1)$ & $S_n$-Orbit Resolved & $\mathcal{O}(m^{k-1})$\,/\,$\mathcal{O}(1)$ \\
\hline
\end{tabular}
\end{table}

For the $k$-order model the parameter dimension is that of the $S_n$-invariant model (Corollary~\ref{cor:basis_dim}): it depends on $k$ but not on $n$, and equals $3$, $8$ and $19$ for $k = 2, 3, 4$. Without any symmetry a $k$-order model has $\Theta(n^{2k})$ parameters. The Shapley cost of the $k$-order model is $\mathcal{O}(m^{k-1})$ per edge in general and $\mathcal{O}(1)$ under symmetry, for fixed $k$ (Section~\ref{sec:shapley_computation}).

While simplicial complexes constrain interactions to downward-closed vertex subsets and ERGMs frequently face computational sampling degeneracy in partition functions, restricting the M\"obius support over $2^{E^*}$ yields a direct linear coordinate system. This ensures higher-order interactions are captured without sacrificing exact, polynomial-time game-theoretic evaluations along the main diagonal of the hypercube.

The $k$-order model is closely related to ERGMs. Under vertex symmetry, a $k$-order random graph is an ERGM whose sufficient statistics are the counts of all graphs with at most $k$ edges, as in the Markov graphs of Frank and Strauss \cite{frank1986} and their later specifications \cite{snijders2006}. What the M\"obius formulation adds is a canonical, complete and linearly independent basis for this family, ordered by the number of edges, together with the exact structural results of Sections~\ref{sec:phase_transitions} and~\ref{sec:k_order}.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%        SECTION     2     : BOOLEAN LATTICES AND SET FUNCTIONS ON EDGE SPACES
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\section{Boolean Lattices and Set Functions on Edge Spaces}
\label{sec:lattice}

\subsection{The Edge-Set Boolean Lattice and Canonical Embedding}
\label{sec:canonical_embedding}
Let $V$ be a finite vertex set with $|V| = n$, and let $E^* = \binom{V}{2}$ denote the complete edge set of $K_n$, with cardinality $m = \binom{n}{2}$. The power set $2^{E^*}$, ordered by set inclusion, forms a finite Boolean lattice of dimension $m$. Every element $S \in 2^{E^*}$ represents a specific subgraph of $K_n$. 

By shifting our analytical locus from the vertex set to the edge set $E^*$, we canonically embed classical random graphs into an edge-centric Boolean algebra $2^{E^*}$, where global topological constraints are transparently tracked via set functions while preserving all underlying relational information \cite{rossi2019}.

\subsection{Set Functions and M\"obius Inversion}
\label{sec:mobius_inversion}
A set function on the edge space is a mapping $f: 2^{E^*} \to \mathbb{R}$ with the normalization condition $f(\emptyset) = 0$. By standard combinatorial lattice theory and M\"obius inversion principles \cite{rota1964}, any such set function can be uniquely represented via its M\"obius inversion $\mu: 2^{E^*} \to \mathbb{R}$, defined through the relation:
\[
f(S) = \sum_{T \subseteq S} \mu(T)
\]
The inverse transformation yields the M\"obius coefficients explicitly for any $T \subseteq E^*$:
\[
\mu(T) = \sum_{R \subseteq T} (-1)^{|T \setminus R|} f(R)
\]
These coefficients $\mu(T)$ measure the pure, irreducible interaction contribution of the exact edge subset $T$, stripping away all lower-order subset effects.

\subsection{Gibbs Measures of Edge-Space Set Functions}
\label{sec:gibbs_definition}
Throughout this paper a set function on the edge space defines a random graph through its Gibbs measure. We use the energy convention: $f$ plays the role of a Hamiltonian, and subgraphs of lower energy are more likely.

\begin{definition}[Gibbs Edge Measure]
\label{def:gibbs}
Let $f: 2^{E^*} \to \mathbb{R}$ with $f(\emptyset) = 0$. The Gibbs edge measure of $f$ is the probability distribution on the subgraphs of $K_n$
\[
\mathbb{P}_f(S) = \frac{1}{Z_f} \exp(-f(S)), \qquad Z_f = \sum_{S \subseteq E^*} \exp(-f(S)).
\]
\end{definition}

Under this convention a negative M\"obius coefficient $\mu(T) < 0$ lowers the energy of every subgraph containing $T$, so it favours the joint presence of the edges in $T$ (an attractive interaction). A positive coefficient disfavours it (a repulsive interaction). Every strictly positive distribution on $2^{E^*}$ is $\mathbb{P}_f$ for exactly one normalized $f$, namely $f(S) = \log \mathbb{P}(\emptyset) - \log \mathbb{P}(S)$.

\subsection{Recovering Classical Models: The $k=1$ Case}
\label{sec:degenerate_baseline}
To anchor our approach within classical random graph theory, we examine the Erd\H{o}s--R\'enyi model $G(n,p)$ through this lattice lens.

\begin{proposition}
\label{prop:er_baseline}
Let $0 < p < 1$ and $\theta = \log\frac{1-p}{p}$. The Erd\H{o}s--R\'enyi model $G(n,p)$ is the Gibbs edge measure of the modular (additive) set function $f(S) = \theta |S|$, whose M\"obius inversion is supported exclusively on the singleton atoms of $2^{E^*}$, with $\mu(\{e\}) = \theta$ for all $e \in E^*$ and $\mu(T) = 0$ for all $|T| > 1$. More generally, $\mathbb{P}_f$ has independent edges if and only if $f$ is modular, in which case edge $e$ is present with probability $p_e = (1 + e^{\mu(\{e\})})^{-1}$.
\end{proposition}

\begin{proof}
If $f(S) = \sum_{e \in S} \mu(\{e\})$, then $\exp(-f(S)) = \prod_{e \in S} e^{-\mu(\{e\})}$ factorizes over edges and $Z_f = \prod_{e \in E^*} (1 + e^{-\mu(\{e\})})$, so $\mathbb{P}_f(S) = \prod_{e \in S} p_e \prod_{e \notin S} (1 - p_e)$ with $p_e = (1 + e^{\mu(\{e\})})^{-1}$. For $\mu(\{e\}) = \theta$ this gives $p_e = p$, which is $G(n,p)$. Conversely, if the edges are independent with probabilities $p_e \in (0,1)$, then $f(S) = \log \mathbb{P}(\emptyset) - \log \mathbb{P}(S) = \sum_{e \in S} \log\frac{1-p_e}{p_e}$ is modular.
\end{proof}

Thus $G(n,p)$ is the $k=1$ case: all M\"obius interaction terms of order two or more vanish.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%    SECTION    3  :  K-ORDER RANDOM GRAPHS AND THEIR SYMMETRY CLASSES
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\section{$k$-Order Random Graphs and Their Symmetry Classes}
\label{sec:k_order}
This section defines $k$-order random graphs and organizes their parameterizations by symmetry. Three groups of edge permutations matter: the trivial group, the group $G_{\text{induced}} \cong S_n$ induced by relabelling vertices, and the full symmetric group $S_{E^*}$. They give three nested model classes, with $\Theta(n^{2k})$, $\mathcal{O}_k(1)$ and $k$ parameters respectively (Table~\ref{tab:symmetry_hierarchy}).

\subsection{Definition of $k$-Order Support}
\label{sec:k_support}
A set function $f: 2^{E^*} \to \mathbb{R}$ is of \textbf{order $k$} if its M\"obius inversion $\mu$ \cite{rota1964} (Section~\ref{sec:mobius_inversion}) vanishes on every subset of more than $k$ edges:
\[
\mu(T) = 0 \quad \text{whenever } |T| > k.
\]
Every non-zero M\"obius coefficient then corresponds to an interaction among at most $k$ specific edges of $K_n$. The classical Erd\H{o}s--R\'enyi model $G(n,p)$ of Section~\ref{sec:degenerate_baseline} is the $k=1$ case, where the support consists of singletons only.

\begin{definition}[$k$-Order Random Graph]
\label{def:k_order_random_graph}
A \textbf{$k$-order random graph} on $n$ vertices is the Gibbs edge measure (Definition~\ref{def:gibbs})
\[
\mathbb{P}_f(S) = \frac{1}{Z_f} \exp\Big(-\sum_{T \subseteq S,\ |T| \le k} \mu(T)\Big)
\]
of a normalized set function $f$ of order at most $k$. Its parameters are the M\"obius coefficients $\mu(T)$, $1 \le |T| \le k$.
\end{definition}

By Proposition~\ref{prop:er_baseline}, the $1$-order random graphs are exactly the independent-edge models, and $G(n,p)$ is the symmetric one among them.

\subsection{Invariance under a Group of Edge Permutations}
\label{sec:group_invariance}
A permutation $\sigma$ of $E^*$ acts on edge subsets by $\sigma(T) = \{\sigma(e) : e \in T\}$. For a subgroup $G \le S_{E^*}$, a set function $f$ is \textbf{$G$-invariant} if $f(\sigma(S)) = f(S)$ for all $\sigma \in G$ and $S \subseteq E^*$. Since each $\sigma$ preserves cardinality, the $G$-orbits on $2^{E^*}$ refine the classes of subsets of equal size. We write $\Omega_j(G)$ for the set of $G$-orbits on $j$-edge subsets.

\begin{lemma}[Invariance of M\"obius Coefficients]
\label{lem:mobius_invariance}
Let $G \le S_{E^*}$. A set function $f$ is $G$-invariant if and only if its M\"obius inversion is: $\mu(\sigma(T)) = \mu(T)$ for all $\sigma \in G$ and $T \subseteq E^*$.
\end{lemma}

\begin{proof}
Let $f$ be $G$-invariant and $\sigma \in G$. The map $R' \mapsto \sigma(R')$ is a bijection from the subsets of $T$ onto the subsets of $\sigma(T)$ that preserves cardinality, so
\[
\mu(\sigma(T)) = \sum_{R \subseteq \sigma(T)} (-1)^{|\sigma(T) \setminus R|} f(R) = \sum_{R' \subseteq T} (-1)^{|T \setminus R'|} f(\sigma(R')) = \mu(T).
\]
Conversely, if $\mu$ is $G$-invariant, then $f(\sigma(S)) = \sum_{T \subseteq \sigma(S)} \mu(T) = \sum_{T' \subseteq S} \mu(\sigma(T')) = f(S)$.
\end{proof}

\begin{proposition}[Dimension of an Invariant Model Class]
\label{prop:invariant_dimension}
Let $G \le S_{E^*}$ and let $\mathcal{V}_k(G)$ be the real vector space of $G$-invariant normalized set functions of order at most $k$. The map
\[
(\mu_{\mathcal{O}})_{\mathcal{O}} \longmapsto f, \qquad f(S) = \sum_{j=1}^{k} \sum_{\mathcal{O} \in \Omega_j(G)} \mu_{\mathcal{O}}\, N_{\mathcal{O}}(S), \qquad N_{\mathcal{O}}(S) = |\{T \in \mathcal{O} : T \subseteq S\}|,
\]
is a linear isomorphism from $\mathbb{R}^{\Omega_1(G) \cup \dots \cup \Omega_k(G)}$ onto $\mathcal{V}_k(G)$, so $\dim \mathcal{V}_k(G) = \sum_{j=1}^{k} |\Omega_j(G)|$. If $G \le G'$, then $\mathcal{V}_k(G') \subseteq \mathcal{V}_k(G)$.
\end{proposition}

\begin{proof}
M\"obius inversion is a linear bijection between normalized set functions and functions $\mu$ on $2^{E^*}$ with $\mu(\emptyset) = 0$. Order at most $k$ means that $\mu$ is supported on subsets of size $1$ to $k$, and by Lemma~\ref{lem:mobius_invariance} $G$-invariance means that $\mu$ is constant on each $G$-orbit, with value $\mu_{\mathcal{O}}$ on $\mathcal{O}$. Grouping the terms of $f(S) = \sum_{T \subseteq S} \mu(T)$ by orbit gives the formula. A $G'$-invariant function is invariant under every subgroup of $G'$.
\end{proof}

The three groups of interest are nested, $\{\mathrm{id}\} \le G_{\text{induced}} \le S_{E^*}$, so their model classes are nested in the opposite order:
\[
\mathcal{V}_k(S_{E^*}) \subseteq \mathcal{V}_k(G_{\text{induced}}) \subseteq \mathcal{V}_k(\{\mathrm{id}\}).
\]
Without symmetry every subset is its own orbit, and a $k$-order set function has
\[
\dim \mathcal{V}_k(\{\mathrm{id}\}) = \sum_{j=1}^{k} \binom{m}{j} = \Theta(n^{2k}) \quad (k \text{ fixed})
\]
free coefficients, against $2^{m} - 1$ for an unrestricted normalized set function. Sections~\ref{sec:admissible_subgroup} and~\ref{sec:support_collapse} treat the two symmetric classes. For $k = 1$ they coincide, because both groups act transitively on $E^*$: the symmetric $1$-order random graph is $G(n,p)$.

\subsection{Vertex Symmetry and the Subgraph-Count Representation}
\label{sec:admissible_subgroup}
Symmetry under relabelling the vertices is the natural requirement for a random graph model that does not distinguish vertices.

\begin{definition}[Admissible Edge Permutation Subgroup]
\label{def:g_induced}
Let $S_n$ act on the vertex set $V = \{1, \dots, n\}$. The homomorphism $\rho: S_n \to S_{E^*}$ maps each vertex permutation $\sigma$ to the edge permutation $\rho(\sigma)(\{u,v\}) = \{\sigma(u), \sigma(v)\}$. For $n \ge 3$, $\rho$ is injective, so its image $G_{\text{induced}} = \rho(S_n) \cong S_n$, the admissible edge permutation subgroup, has order $n!$, against $m!$ for $S_{E^*}$. (For $n = 2$ there is a single edge and $G_{\text{induced}}$ is trivial.)
\end{definition}

For $T \subseteq E^*$, let $H(T)$ be the graph formed by the edges of $T$ and their endpoints. Two $j$-edge subsets lie in the same $G_{\text{induced}}$-orbit exactly when the graphs they span are isomorphic. So $\Omega_j(S_n) := \Omega_j(G_{\text{induced}})$ is in bijection with the isomorphism classes of graphs with $j$ edges, no isolated vertices and at most $n$ vertices. We write $H_{\mathcal{O}}$ for the graph of orbit $\mathcal{O}$ and $v_{\mathcal{O}}$ for its number of vertices.

\begin{theorem}[Canonical $k$-Order Orbit Representation]
\label{thm:canonical_orbit}
Let $f: 2^{E^*} \to \mathbb{R}$ be a normalized $G_{\text{induced}}$-invariant set function of order at most $k$. Then $f$ has a unique representation
\[
f(S) = \sum_{j=1}^{k} \sum_{\mathcal{O} \in \Omega_j(S_n)} \mu_{\mathcal{O}}\, N_{\mathcal{O}}(S),
\]
where $N_{\mathcal{O}}(S)$ is the number of subgraphs of $S$ isomorphic to $H_{\mathcal{O}}$. The orbit $\mathcal{O}$ has
\[
|\mathcal{O}| = N_{\mathcal{O}}(E^*) = \frac{(n)_{v_{\mathcal{O}}}}{|\mathrm{Aut}(H_{\mathcal{O}})|}, \qquad (n)_v = n(n-1)\cdots(n-v+1),
\]
elements.
\end{theorem}

\begin{proof}
The representation and its uniqueness are Proposition~\ref{prop:invariant_dimension} for $G = G_{\text{induced}}$, since $N_{\mathcal{O}}(S)$ counts the $T \in \mathcal{O}$ with $T \subseteq S$, that is, the copies of $H_{\mathcal{O}}$ in $S$. For the orbit size, each of the $(n)_{v_{\mathcal{O}}}$ injective maps from the vertices of $H_{\mathcal{O}}$ into $V$ gives a copy of $H_{\mathcal{O}}$ in $K_n$, and each copy arises from exactly $|\mathrm{Aut}(H_{\mathcal{O}})|$ such maps.
\end{proof}

A $G_{\text{induced}}$-invariant $k$-order random graph is therefore the exponential family whose sufficient statistics are the subgraph counts $N_{\mathcal{O}}$ of all graphs with at most $k$ edges (Section~\ref{sec:paradigm_comparison}). Table~\ref{tab:orbits_k3} lists these graphs for $k \le 3$.

\begin{table}[h!]
\centering
\small
\caption{The $G_{\text{induced}}$-orbits of edge subsets with at most three edges.}
\label{tab:orbits_k3}
\begin{tabular}{llcccc}
\hline
$j$ & Orbit graph $H_{\mathcal{O}}$ & $v_{\mathcal{O}}$ & $|\mathrm{Aut}(H_{\mathcal{O}})|$ & $|\mathcal{O}|$ & $|\mathcal{O}|$ at $n = 6$ \\
\hline
1 & edge $K_2$ & 2 & 2 & $(n)_2/2$ & 15 \\
\hline
2 & wedge (path $P_3$) & 3 & 2 & $(n)_3/2$ & 60 \\
  & two disjoint edges $2K_2$ & 4 & 8 & $(n)_4/8$ & 45 \\
\hline
3 & triangle $K_3$ & 3 & 6 & $(n)_3/6$ & 20 \\
  & star $K_{1,3}$ & 4 & 6 & $(n)_4/6$ & 60 \\
  & path $P_4$ & 4 & 2 & $(n)_4/2$ & 180 \\
  & wedge and disjoint edge $P_3 \cup K_2$ & 5 & 4 & $(n)_5/4$ & 180 \\
  & three disjoint edges $3K_2$ & 6 & 48 & $(n)_6/48$ & 15 \\
\hline
\end{tabular}
\end{table}

At $n = 6$ the orbits of each size partition the $j$-edge subsets: $60 + 45 = 105 = \binom{15}{2}$ and $20 + 60 + 180 + 180 + 15 = 455 = \binom{15}{3}$.

\begin{corollary}[Basis Dimensionality]
\label{cor:basis_dim}
Let $g_j(n)$ be the number of isomorphism classes of graphs with $j$ edges, no isolated vertices and at most $n$ vertices. Then
\[
\dim \mathcal{V}_k(G_{\text{induced}}) = \sum_{j=1}^{k} g_j(n).
\]
A graph with $j$ edges and no isolated vertices has at most $2j$ vertices, so $g_j(n) = g_j$, the number of graphs with $j$ edges and no isolated vertices, for $n \ge 2j$. With $g_1, g_2, g_3, g_4 = 1, 2, 5, 11$ this gives $\dim \mathcal{V}_k(G_{\text{induced}}) = 1, 3, 8, 19$ for $k = 1, 2, 3, 4$ and every $n \ge 2k$, independently of $n$. Table~\ref{tab:dims_small_n} gives the values for smaller $n$.
\end{corollary}

\begin{proof}
The first formula is Proposition~\ref{prop:invariant_dimension} with the bijection between $\Omega_j(S_n)$ and the graphs counted by $g_j(n)$. The rest follows from $v_{\mathcal{O}} \le 2j$.
\end{proof}

\begin{table}[h!]
\centering
\small
\caption{$\dim \mathcal{V}_k(G_{\text{induced}})$ for small $n$, from exhaustive enumeration of the $j$-edge subsets of $K_n$ up to isomorphism ($n \le 8$, $j \le 4$; script \texttt{code/paper-1/orbit\_dimensions.py}). The last row holds for every $n \ge 2k$ by Corollary~\ref{cor:basis_dim}.}
\label{tab:dims_small_n}
\begin{tabular}{lcccc}
\hline
$n$ & $k=1$ & $k=2$ & $k=3$ & $k=4$ \\
\hline
3 & 1 & 2 & 3 & 3 \\
4 & 1 & 3 & 6 & 8 \\
5 & 1 & 3 & 7 & 13 \\
6 & 1 & 3 & 8 & 17 \\
7 & 1 & 3 & 8 & 18 \\
$\ge 2k$ & 1 & 3 & 8 & 19 \\
\hline
\end{tabular}
\end{table}

\subsection{Full Edge Symmetry and Topological Blindness}
\label{sec:support_collapse}
The largest symmetry group, $S_{E^*}$, ignores the vertex structure altogether.

\begin{lemma}[Edge-Exchangeable M\"obius Support Collapse]
\label{lem:support_collapse}
If $f$ is $S_{E^*}$-invariant, then $\mu(T) = \mu_{|T|}$ depends only on $|T|$. If $f$ also has order at most $k$, then
\[
f(S) = \sum_{j=1}^{k} \mu_j \binom{|S|}{j},
\]
and $\dim \mathcal{V}_k(S_{E^*}) = k$ for $k \le m$.
\end{lemma}

\begin{proof}
$S_{E^*}$ acts transitively on the subsets of each cardinality, so $\Omega_j(S_{E^*})$ has a single orbit, the $j$-edge subsets, and Lemma~\ref{lem:mobius_invariance} gives $\mu(T) = \mu_{|T|}$. A set $S$ contains $\binom{|S|}{j}$ subsets of size $j$, and Proposition~\ref{prop:invariant_dimension} gives the dimension.
\end{proof}

Within the vertex-symmetric class, the edge-exchangeable functions are exactly those whose orbit coefficients depend only on the number of edges: $\mu_{\mathcal{O}} = \mu_j$ for every $\mathcal{O} \in \Omega_j(S_n)$. The price of this reduction is that the model no longer sees the shape of a graph.

\begin{theorem}[Topological Blindness of $S_{E^*}$ Symmetry]
\label{thm:topological_blindness}
A set function $f$ is $S_{E^*}$-invariant if and only if $f(S)$ depends only on $|S|$. In particular, the Gibbs measure of an $S_{E^*}$-invariant $f$ gives the same probability to any two subgraphs with the same number of edges.
\end{theorem}

\begin{proof}
$S_{E^*}$ acts transitively on the subsets of each size, so $f(\sigma(S)) = f(S)$ for all $\sigma$ holds exactly when $f$ is constant on each size class.
\end{proof}

For example, a star $K_{1,s}$, a matching $sK_2$ and a cycle $C_s$ have the same energy and the same probability. Edge-exchangeable models are therefore an isotropic baseline: Section~\ref{sec:phase_transitions} shows that they are exact mixtures of $G(n,M)$ models, which is what makes them fully solvable. Motif effects such as triangle closure require the vertex-symmetric class. Table~\ref{tab:symmetry_hierarchy} summarizes the three classes and where each is used.

\begin{table}[h!]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{The symmetry hierarchy of $k$-order random graphs.}
\label{tab:symmetry_hierarchy}
\begin{tabular}{llll}
\hline
\textbf{Symmetry} & \textbf{Parameters} & \textbf{Energy $f(S)$} & \textbf{Used in} \\
\hline
none & $\sum_{j \le k} \binom{m}{j} = \Theta(n^{2k})$ & $\sum_{T \subseteq S} \mu(T)$ & Sections~\ref{sec:submodularity_fkg}, \ref{sec:max_entropy_derivation}, Theorem~\ref{thm:shapley} \\
$G_{\text{induced}} \cong S_n$ & $1, 3, 8, 19$ ($k \le 4$, $n \ge 2k$) & $\sum_{\mathcal{O}} \mu_{\mathcal{O}} N_{\mathcal{O}}(S)$ & Sections~\ref{sec:hessian_curvature}, \ref{sec:wedge_catalysis}, \ref{sec:computational_mechanics} \\
$S_{E^*}$ & $k$ & $\sum_{j} \mu_j \binom{|S|}{j}$ & Sections~\ref{sec:hessian_curvature}, \ref{sec:phase_transitions} \\
\hline
\end{tabular}
\end{table}
\subsection{Submodularity and FKG Lattice Correlation Bounds}
\label{sec:submodularity_fkg}
To characterize the global qualitative mechanics of $k$-order interaction fields over the Boolean lattice $2^{E^*}$, we establish the algebraic conditions under which $f$ exhibits diminishing marginal returns (submodularity) and satisfies FKG positive association.

\begin{definition}[Submodular Edge-Space Function]
A set function $f: 2^{E^*} \to \mathbb{R}$ is submodular if for all edge subsets $S \subseteq T \subset E^*$ and any edge $e \notin T$:
\[
f(S \cup \{e\}) - f(S) \ge f(T \cup \{e\}) - f(T)
\]
\end{definition}

\begin{proposition}[M\"obius Characterization of Submodularity]
\label{prop:submodular_symmetric}
Let $f: 2^{E^*} \to \mathbb{R}$ be a $k$-order dependent set function with M\"obius inversion $\mu_f$. Under edge-exchangeable symmetry $S_{E^*}$ (where $\mu_f(R) = \mu_{|R|}$ for all $R \subseteq E^*$), $f$ is submodular if and only if the higher-order M\"obius potentials satisfy:
\[
\sum_{j=2}^{k} \mu_j \binom{s}{j-2} \le 0 \quad \text{for } s = 0, 1, \dots, m-2.
\]
A sufficient condition for submodularity is that $\mu_j \le 0$ for all $2 \le j \le k$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:support_collapse}, the marginal $f(S \cup \{e\}) - f(S) = \sum_{j=1}^{k} \mu_j \binom{s}{j-1}$, $e \notin S$, depends only on $s = |S|$, with $0 \le s \le m-1$. Submodularity says that this marginal is non-increasing in $s$, and by Pascal's rule its increment from $s$ to $s+1$ is $\sum_{j=2}^{k} \mu_j \binom{s}{j-2}$. If all $\mu_j \le 0$ for $j \ge 2$, every increment is non-positive.
\end{proof}

Whereas the order bound limits which subsets carry interactions ($\mu_f(R) = 0$ for $|R| > k$), submodularity constrains their signs: it requires the cumulative marginal synergies $f(T \cup \{e\}) - f(T) - f(S \cup \{e\}) + f(S) = \sum_{R \subseteq T,\, R \not\subseteq S} \mu_f(R \cup \{e\})$ to be non-positive for all $S \subseteq T$ and $e \notin T$.

\begin{theorem}[FKG Monotone Correlation Bounds]
\label{thm:fkg}
Let $f: 2^{E^*} \to \mathbb{R}$ be a submodular set function. The induced Gibbs probability measure $\mathbb{P}(S) \propto \exp(-f(S))$ satisfies the FKG (Fortuin--Kasteleyn--Ginibre) lattice inequality \cite{fortuin1971}. Consequently, for any two monotonically increasing graph properties $\mathcal{A}, \mathcal{B} \subseteq 2^{E^*}$ (i.e., monotone families of edge subsets, such as connectivity or giant component emergence):
\[
\mathbb{P}(\mathcal{A} \cap \mathcal{B}) \ge \mathbb{P}(\mathcal{A}) \cdot \mathbb{P}(\mathcal{B})
\]
Negative M\"obius interaction potentials of $f$ ($\mu_f(R) \le 0$ for $|R| \ge 2$) yield positive potentials for $-f$, inducing attractive edge correlations in $\mathbb{P}(S)$.
\end{theorem}
\begin{proof}
Consider the finite Boolean distributive lattice $L = (2^{E^*}, \subseteq, \cap, \cup)$. The induced Gibbs probability measure $\mathbb{P}(S) = Z^{-1} \exp(-f(S))$ satisfies the FKG lattice condition if and only if for all edge subsets $A, B \subseteq E^*$:
\[
\mathbb{P}(A \cup B) \, \mathbb{P}(A \cap B) \ge \mathbb{P}(A) \, \mathbb{P}(B)
\]
Taking natural logarithms on both sides, this condition simplifies to:
\[
-f(A \cup B) - f(A \cap B) \ge -f(A) - f(B) \iff f(A \cup B) + f(A \cap B) \le f(A) + f(B)
\]
which is precisely the definition of submodularity on $2^{E^*}$. Applying the FKG inequality \cite{fortuin1971} to the characteristic indicator functions $\mathbf{1}_{\mathcal{A}}, \mathbf{1}_{\mathcal{B}}$ of any monotone increasing graph properties $\mathcal{A}, \mathcal{B} \subseteq 2^{E^*}$ yields:
\[
\mathbb{E}[\mathbf{1}_{\mathcal{A}} \mathbf{1}_{\mathcal{B}}] \ge \mathbb{E}[\mathbf{1}_{\mathcal{A}}] \cdot \mathbb{E}[\mathbf{1}_{\mathcal{B}}] \implies \mathbb{P}(\mathcal{A} \cap \mathcal{B}) \ge \mathbb{P}(\mathcal{A}) \cdot \mathbb{P}(\mathcal{B})
\]
which proves the positive association of monotone edge events under bounded M\"obius interaction fields.
\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%       SECTION    4
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\section{Maximum Entropy and the Mean-Field Free Energy}
\label{sec:max_entropy_degeneracy}

\subsection{Maximum Entropy Derivation over the Edge Hypercube}
\label{sec:max_entropy_derivation}
To construct a canonical probability measure over the Boolean lattice $2^{E^*}$ without introducing unverified structural constraints beyond specified $k$-order interaction marginals, we apply Jaynes' Maximum Entropy Principle \cite{jaynes1957}.

\begin{theorem}[Maximum Entropy $k$-Order Distribution]
Let $\mathcal{P}(2^{E^*})$ be the space of probability distributions over the subgraphs of $K_n$. Given expected interaction constraints $\mathbb{E}_P[u_T] = \alpha_T$ for all edge subsets $T \subseteq E^*$ with $1 \le |T| \le k$ (where $u_T(S) = \mathbf{1}_{T \subseteq S}$ denotes the unanimity game basis function), the distribution $P^* \in \mathcal{P}(2^{E^*})$ that maximizes the Gibbs-Shannon entropy
\[
H(P) = -\sum_{S \subseteq E^*} P(S) \log P(S)
\]
is unique and, whenever some strictly positive distribution satisfies the constraints, it is the $k$-order random graph (Definition~\ref{def:k_order_random_graph}):
\[
P^*(S) = \frac{1}{Z} \exp \left( - \sum_{T \subseteq S, |T| \le k} \mu_f(T) \right) = \frac{1}{Z} \exp(-f(S))
\]
where  $Z = \sum_{S \subseteq E^*} \exp(-f(S))$ is the normalizing constant and $f: 2^{E^*} \to \mathbb{R}$ is a set function with M\"obius support bounded by order $k$.
\end{theorem}

\begin{proof}
Formulating the constrained optimization problem via Lagrange multipliers $\lambda_0$ (for normalization) and $-\mu(T)$ for each constraint $T \in X^*$, where $X^* = \{T : 1 \le |T| \le k\}$ (the sign is chosen to match Definition~\ref{def:gibbs}):
\[
\mathcal{L}(P, \lambda_0, \mu) = -\sum_{S \subseteq E^*} P(S) \log P(S) - \lambda_0 \left( \sum_{S \subseteq E^*} P(S) - 1 \right) - \sum_{T \in X^*} \mu(T) \left( \sum_{S \supseteq T} P(S) - \alpha_T \right)
\]
Exchanging the order of summation in the constraint term yields $\sum_{T \in X^*} \mu(T) \sum_{S \supseteq T} P(S) = \sum_{S \subseteq E^*} P(S) \sum_{T \subseteq S, T \in X^*} \mu(T)$. Differentiating with respect to $P(S)$ and setting to zero:
\[
\frac{\partial \mathcal{L}}{\partial P(S)} = -\log P(S) - 1 - \lambda_0 - \sum_{T \subseteq S, T \in X^*} \mu(T) = 0
\]
Solving for $P(S)$ gives $P^*(S) = \exp(-1 - \lambda_0) \exp\left( -\sum_{T \subseteq S, T \in X^*} \mu(T) \right)$. Absorbing the constant $\exp(1 + \lambda_0)$ into the normalizing term $Z$ and setting $f(S) = \sum_{T \subseteq S, T \in X^*} \mu(T)$ completes the proof. Uniqueness follows from the strict concavity of Gibbs-Shannon entropy on the convex constraint set. When a strictly positive feasible distribution exists, the maximizer is strictly positive, so the stationarity condition above applies.
\end{proof}

\subsection{Curvature of the Mean-Field Free Energy}
\label{sec:ergm_degeneracy_avoidance}
A central limitation in classical Exponential Random Graph Models (ERGMs) is \emph{model degeneracy}, wherein parameter choices trigger discontinuous phase transitions that collapse MCMC sampling onto trivial full ($K_n$) or empty ($\bar{K}_n$) graphs \cite{chatterjee2013, handcock2003}. In a mean-field variational framework over the edge hypercube $[0,1]^m$, degeneracy manifests as non-convexity in the variational free energy $\Phi(\mathbf{x}) = F(\mathbf{x}) + S(\mathbf{x})$ of the Gibbs edge measure $\mathbb{P}_f \propto \exp(-f)$ (minimizing $\Phi$ over product measures gives the mean-field approximation of $\mathbb{P}_f$), where $F(\mathbf{x})$ is the multilinear extension of $f(S)$ and $S(\mathbf{x}) = \sum_{e \in E^*} [x_e \log x_e + (1-x_e)\log(1-x_e)]$ represents the edge-wise entropy.

\begin{theorem}[Strict Convexity of the Mean-Field Free Energy]
\label{thm:mean_field_convexity}
Let $F: [0,1]^{m} \to \mathbb{R}$ be the continuous multilinear extension of a $k$-order set function $f$ on $m = \binom{n}{2}$ edges. Suppose the M\"obius interaction coefficients satisfy the density normalization bound $|\mu(T)| \le \frac{C}{n^{2(|T|-1)}}$ for all $2 \le |T| \le k$, with a constant $C > 0$. Then:
\begin{enumerate}
    \item The spectral norm of the energy Hessian $H_F(\mathbf{x}) = \nabla^2 F(\mathbf{x})$ is bounded uniformly across the hypercube: $\sigma_{\max}(H_F(\mathbf{x})) \le C' := \frac{\sqrt{e}}{2}\, C$, for every $n$ and every $k$.
    \item If $C < 4$, the mean-field free energy $\Phi(\mathbf{x})$ has a strictly positive-definite Hessian $\nabla^2 \Phi(\mathbf{x}) \succeq (4 - C')\,\mathbf{I} \succ 0$ throughout the interior $(0,1)^m$. Hence $\Phi$ is strictly convex and the mean-field approximation of $\mathbb{P}_f$ has a unique minimizer: it shows no coexisting phases.
\end{enumerate}
\end{theorem}

\begin{proof}
The multilinear extension $F(\mathbf{x})$ over $[0,1]^m$ takes the explicit polynomial form:
\[
F(\mathbf{x}) = \sum_{T \subseteq E^*, |T| \le k} \mu(T) \prod_{e \in T} x_e
\]
The second partial derivatives for distinct edges $e_1 \neq e_2$ are given by:
\[
\frac{\partial^2 F}{\partial x_{e_1} \partial x_{e_2}} = \sum_{T \supseteq \{e_1, e_2\}, |T| \le k} \mu(T) \prod_{e \in T \setminus \{e_1, e_2\}} x_e
\]
Since every $x_e \in [0,1]$, each product above is at most $1$ in absolute value. For fixed cardinality $|T| = j \in \{2, \dots, k\}$, the number of edge subsets $T \subseteq E^*$ containing both $e_1$ and $e_2$ is $\binom{m-2}{j-2}$. The diagonal of $H_F$ vanishes because $F$ is multilinear, so by Gershgorin's Circle Theorem~\cite{gershgorin1931} every eigenvalue of the symmetric matrix $H_F(\mathbf{x})$ lies in $[-R, R]$, where $R$ is the largest absolute row sum. Using $(m-1)\binom{m-2}{j-2} \le m^{j-1}/(j-2)!$ and $m \le n^2/2$:
\begin{align*}
R &\le \max_{e_1} \sum_{e_2 \neq e_1} \left| \frac{\partial^2 F}{\partial x_{e_1} \partial x_{e_2}} \right|
\le \sum_{j=2}^{k} (m-1)\binom{m-2}{j-2} \frac{C}{n^{2(j-1)}} \\
&\le C \sum_{j=2}^{k} \frac{2^{-(j-1)}}{(j-2)!}
\le \frac{C}{2} \sum_{i \ge 0} \frac{2^{-i}}{i!} = \frac{\sqrt{e}}{2}\, C = C'.
\end{align*}
This proves item 1. The Hessian of the free energy is $\nabla^2 \Phi(\mathbf{x}) = H_F(\mathbf{x}) + \mathbf{D}(\mathbf{x})$, where $\mathbf{D}(\mathbf{x}) = \text{diag}\left(\frac{1}{x_e(1-x_e)}\right) \succeq 4\mathbf{I}$. Hence $\nabla^2 \Phi(\mathbf{x}) \succeq (4 - C')\mathbf{I}$, which is positive definite when $C < 4$, since then $C' < 4$. A strictly convex function on the open convex set $(0,1)^m$ has at most one critical point, and $\Phi$ attains its minimum in the interior because $\partial \Phi / \partial x_e \to \mp\infty$ as $x_e \to 0$ or $1$. This proves item 2.
\end{proof}

Theorem~\ref{thm:mean_field_convexity} is a statement about the mean-field approximation, not about $\mathbb{P}_f$ itself: it does not by itself show that $\mathbb{P}_f$ is non-degenerate or that Markov chain samplers mix rapidly. The normalization places the model in the weak-coupling (high-temperature) regime of dense exponential random graph models, where Bhamidi, Bresler and Sly proved rapid mixing of Glauber dynamics for a related class of subgraph-count models \cite{bhamidi2011}, and where the degenerate behaviour analysed by Chatterjee and Diaconis \cite{chatterjee2013} does not occur. Extending such results to general $k$-order random graphs is left open (Section~\ref{sec:discussion_conclusion}). For edge-exchangeable models, Section~\ref{sec:phase_transitions} settles the question exactly: under the same scaling the edge density of $\mathbb{P}_f$ itself obeys the mean-field equation (Theorem~\ref{thm:lln}). Beyond the range $C < 4$ the picture can change: in the third-order example of Figure~\ref{fig:mixture_k3}, where $|\mu_3| = 12/m^2$ corresponds to $C \approx 48$, a sparse and a near-complete phase coexist.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%     SECTION    5  MLE AND SHAPLEY
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\section{Multilinear Extensions and Polynomial-Time Shapley Computation}
\label{sec:multilinear_shapley}

\subsection{The Continuous Multilinear Extension}
\label{sec:multilinear_extension}
To analyze global stochastic dynamics and compute cooperative game-theoretic allocations on the edge-space Boolean lattice $2^{E^*}$, we extend the discrete set function $f: 2^{E^*} \to \mathbb{R}$ to a continuous polynomial function $F: [0, 1]^{m} \to \mathbb{R}$ defined over the $m$-dimensional edge hypercube, where $m = \binom{n}{2}$. 

\begin{definition}[Multilinear Extension]
For a set function $f: 2^{E^*} \to \mathbb{R}$, the multilinear extension $F(\mathbf{x})$ evaluated at an edge probability vector $\mathbf{x} = (x_e)_{e \in E^*} \in [0, 1]^{m}$ is defined as the expected value of $f(S)$ under independent edge Bernoulli trials:
\[
F(\mathbf{x}) = \sum_{S \subseteq E^*} \left( \prod_{e \in S} x_e \prod_{e' \in E^* \setminus S} (1 - x_{e'}) \right) f(S)
\]
\end{definition}

Leveraging the unique M\"obius expansion $f(S) = \sum_{T \subseteq S} \mu(T)$ established in Section~\ref{sec:mobius_inversion}, the multilinear extension simplifies algebraically into a multilinear polynomial over $[0,1]^m$:
\[
F(\mathbf{x}) = \sum_{T \subseteq E^*} \mu(T) \prod_{e \in T} x_e
\]
The multilinear extension is a mean-field and game-theoretic tool. $F(\mathbf{x})$ is the expected energy $\mathbb{E}[f(S)]$ when edges are drawn independently with probabilities $\mathbf{x}$; it is not the law of the $k$-order random graph $\mathbb{P}_f$, and $\mathbf{x}$ is not in general the vector of edge marginals of $\mathbb{P}_f$.

\subsection{Gradient Mechanics and the Multilinear Marginal Index}
\label{sec:gradient_mechanics}
The first partial derivatives of $F(\mathbf{x})$ govern local marginal contributions across the edge space.

\begin{definition}[Multilinear Marginal Index]
For any edge $e \in E^*$, the multilinear marginal index $\mathcal{M}_e$ along the symmetric main diagonal of the hypercube $\mathbf{x} = p \mathbf{1} = (p, p, \dots, p)$ is the $e$-th entry of the gradient $\nabla F(p \mathbf{1})$:
\[
\mathcal{M}_e(p) = \frac{\partial F}{\partial x_e}(p \mathbf{1}) = \sum_{T \subseteq E^* : e \in T} \mu(T) p^{|T|-1}
\]
\end{definition}
It is the expected energy change $\mathbb{E}[f(S \cup \{e\}) - f(S \setminus \{e\})]$ when the other edges are independent with probability $p$. It is not a probability; it enters the edge density through the mean-field equation of Proposition~\ref{prop:edge_density}.

Under the edge-exchangeable symmetry $S_{E^*}$ formalized in Section~\ref{sec:support_collapse}, $\mu(T)$ simplifies to the cardinality-dependent parameter $\mu_j$ for $j = |T|$, reducing the gradient along the diagonal to:
\[
\frac{\partial F}{\partial x_e}(p \mathbf{1}) = \sum_{j=1}^{k} \mu_j \binom{m-1}{j-1} p^{j-1}
\]

\subsection{Polynomial-Time Shapley Evaluation}
\label{sec:shapley_computation}
We regard $(E^*, f)$ as a cooperative game whose players are the edges of $K_n$. Since $f(\emptyset) = 0$, its Shapley value \cite{shapley1953} is defined, and the M\"obius coefficients $\mu(T)$ are the Harsanyi dividends of the game \cite{harsanyi1963}. Set functions with M\"obius support of order at most $k$ are the $k$-additive games of Grabisch \cite{grabisch1997}.

\begin{theorem}[Polynomial-Time Shapley Computation]
\label{thm:shapley}
Let $f: 2^{E^*} \to \mathbb{R}$ be a normalized set function of order at most $k$. For every edge $e \in E^*$, the Shapley value is
\[
\phi_e(f) = \sum_{T \ni e,\ |T| \le k} \frac{\mu(T)}{|T|},
\]
which can be evaluated exactly with $\mathcal{O}(m^{k-1}) = \mathcal{O}(n^{2k-2})$ operations for fixed $k$, and with one operation per non-zero coefficient $\mu(T)$, $T \ni e$, when the support is given explicitly.
\end{theorem}

\begin{proof}
The Shapley value is linear in the game, and $f = \sum_{T \neq \emptyset} \mu(T)\, u_T$ with unanimity games $u_T(S) = \mathbf{1}_{T \subseteq S}$. In $u_T$ the players of $T$ are symmetric, players outside $T$ are null, and $u_T(E^*) = 1$, so $\phi_e(u_T) = \mathbf{1}_{e \in T} / |T|$. Summing gives the formula. The number of subsets $T \ni e$ with $|T| \le k$ is $\sum_{j=1}^{k} \binom{m-1}{j-1} = \mathcal{O}(m^{k-1})$.
\end{proof}

\begin{corollary}[Shapley Value under Symmetry]
\label{cor:shapley_symmetric}
If $f$ is invariant under $S_{E^*}$, or under the vertex-induced group $G_{\text{induced}} \cong S_n$ of Section~\ref{sec:admissible_subgroup}, then every edge receives the same value $\phi_e(f) = f(E^*)/m$. Explicitly,
\[
\phi_e(f) = \sum_{j=1}^{k} \frac{\mu_j}{j} \binom{m-1}{j-1} \quad \text{under } S_{E^*},
\]
\[
\phi_e(f) = \frac{1}{m} \sum_{j=1}^{k} \sum_{\mathcal{O} \in \Omega_j(S_n)} \mu_{\mathcal{O}}\, |\mathcal{O}| \quad \text{under } S_n,
\]
where $|\mathcal{O}| = n! / \big((n - v_{\mathcal{O}})!\, |\mathrm{Aut}(H_{\mathcal{O}})|\big)$ for the graph $H_{\mathcal{O}}$ with $v_{\mathcal{O}}$ vertices that represents the orbit. For fixed $k$ both expressions cost $\mathcal{O}(1)$ arithmetic operations in $n$.
\end{corollary}

\begin{proof}
Both groups act transitively on $E^*$, so all edges are symmetric players of an invariant game, and the symmetry and efficiency axioms give $\phi_e(f) = f(E^*)/m$. Under $S_{E^*}$, $f(E^*) = \sum_j \mu_j \binom{m}{j}$ and $\binom{m}{j}/m = \binom{m-1}{j-1}/j$. Under $S_n$, $f(E^*) = \sum_{\mathcal{O}} \mu_{\mathcal{O}} |\mathcal{O}|$ by Theorem~\ref{thm:canonical_orbit}, and $|\mathcal{O}|$ counts the labelled copies of $H_{\mathcal{O}}$ in $K_n$.
\end{proof}

The same closed form follows from Owen's multilinear extension \cite{owen1972}: $\phi_e(f) = \int_0^1 \frac{\partial F}{\partial x_e}(p\mathbf{1})\, dp$, and under $S_{E^*}$ the gradient of Section~\ref{sec:gradient_mechanics} gives $\int_0^1 \sum_{j} \mu_j \binom{m-1}{j-1} p^{j-1} dp = \sum_j \frac{\mu_j}{j}\binom{m-1}{j-1}$.

Under either symmetry the Shapley value cannot distinguish one edge from another, so it carries information only about the total $f(E^*)$. It becomes informative for non-symmetric $k$-order games, for example block-structured coupling (Section~\ref{sec:discussion_conclusion}), where Theorem~\ref{thm:shapley} still gives polynomial-time evaluation.

\subsection{The Multilinear Hessian and Spectral Curvature}
\label{sec:hessian_curvature}
While the gradient $\nabla F(\mathbf{x})$ yields first-order marginals, the geometric interaction curvature across $[0, 1]^{m}$ is governed by the Hessian matrix $H(\mathbf{x}) = \nabla^2 F(\mathbf{x}) \in \mathbb{R}^{m \times m}$.

\begin{proposition}[Hessian Matrix Structure]
Since $F(\mathbf{x})$ is multilinear, all diagonal entries vanish identically: $H_{e,e}(\mathbf{x}) = \frac{\partial^2 F}{\partial x_e^2} = 0$. For distinct edges $e \neq e'$, the off-diagonal entry along the main diagonal $\mathbf{x} = p \mathbf{1}$ is:
\[
H_{e, e'}(p \mathbf{1}) = \frac{\partial^2 F}{\partial x_e \partial x_{e'}} (p \mathbf{1}) = \sum_{j=2}^{k} \mu_j \binom{m-2}{j-2} p^{j-2} \equiv h(p)
\]
\end{proposition}

\begin{theorem}[Spectral Curvature Decomposition]
\label{thm:spectral_curvature}
Under edge-exchangeable symmetry $S_{E^*}$, the Hessian $H(p \mathbf{1})$ is a symmetric matrix with zero diagonal and constant off-diagonal entries $h(p)$. The spectrum of $H(p \mathbf{1})$ consists of exactly two distinct eigenvalues:
\begin{enumerate}
    \item \textbf{Uniform-Direction Eigenvalue:} 
    \[
    \lambda_{1} = (m-1) h(p) = \left( \binom{n}{2} - 1 \right) \sum_{j=2}^{k} \mu_j \binom{m-2}{j-2} p^{j-2}
    \]
    associated with the uniform eigenvector $\mathbf{1} = (1, 1, \dots, 1)^T$. It is the largest eigenvalue when $h(p) \ge 0$ and the smallest when $h(p) < 0$.
    \item \textbf{Degenerate Subspace Eigenvalue:} 
    \[
    \lambda_{\text{orth}} = -h(p)
    \]
    with multiplicity $m-1$ spanning subspace $\mathbf{1}^\perp = \{ \mathbf{v} \in \mathbb{R}^m : \sum_{e} v_e = 0 \}$, which is zero-sum orthogonal.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $H = h(p) (\mathbf{J}_m - \mathbf{I}_m)$, where $\mathbf{J}_m$ is the $m \times m$ matrix of all ones and $\mathbf{I}_m$ is the identity matrix. Applying $H$ to the uniform vector $\mathbf{1}$:
\[
H \mathbf{1} = h(p) (\mathbf{J}_m \mathbf{1} - \mathbf{I}_m \mathbf{1}) = h(p) (m \mathbf{1} - \mathbf{1}) = (m-1) h(p) \mathbf{1}
\]
which proves that $\lambda_{1} = (m-1)h(p)$. For any vector $\mathbf{v} \in \mathbf{1}^\perp$, $\mathbf{J}_m \mathbf{v} = \mathbf{0}$. Thus:
\[
H \mathbf{v} = h(p) (\mathbf{J}_m \mathbf{v} - \mathbf{I}_m \mathbf{v}) = h(p) (\mathbf{0} - \mathbf{v}) = -h(p) \mathbf{v}
\]
which establishes $\lambda_{\text{orth}} = -h(p)$ with multiplicity $\dim(\mathbf{1}^\perp) = m-1$.
\end{proof}

This explicit spectral decomposition connects directly to the variational free energy curvature analyzed in Section~\ref{sec:ergm_degeneracy_avoidance}: under the density scaling $|\mu_j| \le C / n^{2(j-1)}$, the uniform-direction eigenvalue remains bounded as $\lambda_{1} = (m-1)h(p) = \mathcal{O}(n^2) \cdot \mathcal{O}(n^{-2}) = \mathcal{O}(1)$, confirming that entropic regularizers control the global spectrum.

Vertex symmetry determines the spectrum exactly as well, with three eigenvalues instead of two.

\begin{proposition}[Hessian Spectrum under $G_{\text{induced}}$]
\label{prop:hessian_vertex}
Let $n \ge 4$ and let $f$ be $G_{\text{induced}}$-invariant of order at most $k$. For $p \in [0,1]$, let
\[
a(p) = \sum_{T \supseteq \{e, e'\}} \mu(T)\, p^{|T|-2} \quad (e, e' \text{ sharing a vertex}),
\]
\[
b(p) = \sum_{T \supseteq \{e, e''\}} \mu(T)\, p^{|T|-2} \quad (e, e'' \text{ disjoint}),
\]
which do not depend on the choice of the pairs. Then $H_F(p\mathbf{1}) = a(p)\, A + b(p)\, (\mathbf{J} - \mathbf{I} - A)$, where $A$ is the adjacency matrix of the line graph of $K_n$, and its eigenvalues are
\begin{align*}
\lambda_1 &= 2(n-2)\, a(p) + \tbinom{n-2}{2}\, b(p) && \text{(multiplicity } 1\text{, eigenvector } \mathbf{1}), \\
\lambda_2 &= (n-4)\, a(p) - (n-3)\, b(p) && \text{(multiplicity } n-1), \\
\lambda_3 &= -2\, a(p) + b(p) && \text{(multiplicity } n(n-3)/2).
\end{align*}
\end{proposition}

\begin{proof}
By $G_{\text{induced}}$-invariance, $H_{e,e'}(p\mathbf{1}) = \sum_{T \supseteq \{e,e'\}} \mu(T) p^{|T|-2}$ depends only on the orbit of the pair $\{e, e'\}$, and $S_n$ has exactly two orbits on pairs of distinct edges: pairs sharing a vertex and disjoint pairs. The diagonal vanishes because $F$ is multilinear. The line graph of $K_n$ is strongly regular with eigenvalues $2(n-2)$, $n-4$ and $-2$, of multiplicities $1$, $n-1$ and $n(n-3)/2$, the first with eigenvector $\mathbf{1}$ \cite{bollobas2001}. On $\mathbf{1}$, $\mathbf{J} - \mathbf{I} - A$ acts as $m - 1 - 2(n-2) = \binom{n-2}{2}$; on the other two eigenspaces, $\mathbf{J}$ vanishes and $\mathbf{J} - \mathbf{I} - A$ acts as $-1 - \theta$ for the eigenvalue $\theta$ of $A$.
\end{proof}

Under full edge-exchangeability $a = b = h$, and the proposition reduces to Theorem~\ref{thm:spectral_curvature}: $\lambda_1 = (m-1)h$ and $\lambda_2 = \lambda_3 = -h$. The spectral norm $\sigma_{\max}(H_F(p\mathbf{1})) = \max_i |\lambda_i|$ is therefore known exactly. Under the normalization of Theorem~\ref{thm:mean_field_convexity} it is $\mathcal{O}(1)$. With orbit coefficients fixed independently of $n$, a pair sharing a vertex spans $3$ vertices and a disjoint pair spans $4$, so an orbit whose graph has $v$ vertices contributes at most order $n^{v-3}$ to $a$ and $n^{v-4}$ to $b$, so $\lambda_1 = \mathcal{O}(n^{v-2})$ for the largest such $v$ (at most $2k$), and this order is attained when, for example, that orbit graph is a matching and no contributions cancel.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%     SECTION    6    PHASE TRANSITIONS
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Edge-Exchangeable Models: Exact Theory}
\label{sec:phase_transitions}
This section develops the exact theory of $S_{E^*}$-invariant (edge-exchangeable) $k$-order random graphs. They are precisely the mixtures of $G(n,M)$ models whose weights differ from the binomial ones by the exponential of a polynomial of degree $k$ in the edge count (Section~\ref{sec:gnm_mixtures}). Consequently they can be computed and sampled exactly (Section~\ref{sec:exact_computation}), their edge density obeys a law of large numbers and a central limit theorem whose limit is the mean-field equation (Section~\ref{sec:lln_clt}), and every threshold result for $G(n,M)$ transfers to them (Section~\ref{sec:transfer}). Section~\ref{sec:branching_process} treats sparse scalings. Motif-specific effects require the vertex-induced symmetry of Section~\ref{sec:k_order} and are treated in Section~\ref{sec:wedge_catalysis}.

\subsection{Mixtures of $G(n,M)$}
\label{sec:gnm_mixtures}

\begin{theorem}[Mixture Representation]
\label{thm:gnm_mixture}
Let $f$ be a normalized $S_{E^*}$-invariant set function of order at most $k$ with coefficients $\mu_1, \dots, \mu_k$, and let $S \sim \mathbb{P}_f$. Then the edge count $|S|$ has law
\[
w(s) = \mathbb{P}_f(|S| = s) = \frac{1}{Z_f} \binom{m}{s} \exp\Big(-\sum_{j=1}^{k} \mu_j \binom{s}{j}\Big), \qquad s = 0, 1, \dots, m,
\]
and, conditional on $|S| = s$, the graph $S$ is uniformly distributed over the $\binom{m}{s}$ subgraphs of $K_n$ with $s$ edges. In other words, $\mathbb{P}_f$ is the mixture of the Erd\H{o}s--R\'enyi models $G(n,M)$ with mixing law $w$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:support_collapse}, $f(S) = \sum_{j=1}^{k} \mu_j \binom{|S|}{j}$, so $\mathbb{P}_f(S)$ depends on $S$ only through $|S|$. Summing over the $\binom{m}{s}$ subgraphs with $s$ edges gives $w(s)$, and all of them are equally likely given $|S| = s$.
\end{proof}

The converse identifies the edge-exchangeable $k$-order random graphs among all mixtures of $G(n,M)$.

\begin{theorem}[Characterization of Edge-Exchangeable Models]
\label{thm:gnm_converse}
Let $\mathbb{P}$ be a probability measure on $2^{E^*}$ with $\mathbb{P}(S) > 0$ for every $S$. Then $\mathbb{P}$ is $S_{E^*}$-invariant if and only if it is a mixture of the models $G(n,M)$, $M = 0, \dots, m$, with weights $w(s) > 0$. In that case $\mathbb{P} = \mathbb{P}_f$ with $f(S) = \varphi(|S|)$, where
\[
\varphi(s) = \log w(0) - \log \frac{w(s)}{\binom{m}{s}}, \qquad s = 0, 1, \dots, m,
\]
and the M\"obius coefficients of $f$ are the forward differences of $\varphi$ at $0$:
\[
\mu(T) = \Delta^{|T|} \varphi(0), \qquad \Delta^{j} \varphi(0) = \sum_{i=0}^{j} (-1)^{j-i} \binom{j}{i} \varphi(i).
\]
In particular, $f$ has order at most $k$ if and only if $\varphi$ coincides on $\{0, 1, \dots, m\}$ with a polynomial of degree at most $k$, and then $\varphi(s) = \sum_{j=1}^{k} \mu_j \binom{s}{j}$.
\end{theorem}

\begin{proof}
If $\mathbb{P}$ is $S_{E^*}$-invariant, it is constant on each class of subsets of equal size, because $S_{E^*}$ acts transitively on each class. So $\mathbb{P}$ is uniform given $|S| = s$, which is the mixture property with $w(s) = \mathbb{P}(|S| = s)$. Conversely, a mixture of $G(n,M)$ models gives $\mathbb{P}(S) = w(|S|) / \binom{m}{|S|}$, which is invariant. By Section~\ref{sec:gibbs_definition}, $\mathbb{P} = \mathbb{P}_f$ for $f(S) = \log \mathbb{P}(\emptyset) - \log \mathbb{P}(S) = \varphi(|S|)$. For $|T| = j$, the inversion formula gives $\mu(T) = \sum_{R \subseteq T} (-1)^{|T \setminus R|} \varphi(|R|) = \sum_{i=0}^{j} \binom{j}{i} (-1)^{j-i} \varphi(i) = \Delta^j \varphi(0)$. Grouping $f(S) = \sum_{T \subseteq S} \mu(T)$ by $|T|$ gives Newton's forward-difference formula $\varphi(s) = \sum_{j=0}^{s} \binom{s}{j} \Delta^j \varphi(0)$ for $0 \le s \le m$. If $\Delta^j \varphi(0) = 0$ for all $j > k$, this is a polynomial of degree at most $k$ in $s$. Conversely, if $\varphi = q$ on $\{0, \dots, m\}$ for a polynomial $q$ of degree at most $k$, then $\Delta^j \varphi(0) = \Delta^j q(0) = 0$ for $k < j \le m$, since $\Delta^j \varphi(0)$ uses only the values at $0, \dots, j$.
\end{proof}

Thus the edge-exchangeable $k$-order random graphs are exactly the mixtures of $G(n,M)$ with weights $w(s) \propto \binom{m}{s} e^{-q(s)}$ for a polynomial $q$ of degree at most $k$ with $q(0) = 0$. For $k = 1$ the weights are binomial and the mixture is $G(n,p)$, in agreement with Proposition~\ref{prop:er_baseline}.

\subsection{Exact Computation and Sampling}
\label{sec:exact_computation}

\begin{proposition}[Exact Computation]
\label{prop:exact_computation}
In the setting of Theorem~\ref{thm:gnm_mixture}:
\begin{enumerate}
    \item $Z_f = \sum_{s=0}^{m} \binom{m}{s} \exp\big(-\sum_{j=1}^{k} \mu_j \binom{s}{j}\big)$ is a sum of $m+1$ terms.
    \item Drawing $s$ from $w$ and then a uniformly random $s$-subset of $E^*$ gives an exact sample of $\mathbb{P}_f$, in $\mathcal{O}(m)$ operations once $w$ has been computed.
    \item Every edge is present with probability $\bar{p} = \mathbb{E}|S|/m$, and every pair of distinct edges $e \neq e'$ has the same covariance
    \[
    \mathrm{Cov}\big(\mathbf{1}_{e \in S}, \mathbf{1}_{e' \in S}\big) = \frac{\mathrm{Var}|S| - m\bar{p}(1-\bar{p})}{m(m-1)}.
    \]
    Hence the edges are positively correlated if and only if $|S|$ is over-dispersed relative to $\mathrm{Bin}(m, \bar{p})$.
\end{enumerate}
\end{proposition}

\begin{proof}
Items 1 and 2 restate Theorem~\ref{thm:gnm_mixture}. For item 3, given $|S| = s$ we have $\mathbb{P}(e \in S) = s/m$ and $\mathbb{P}(e, e' \in S) = s(s-1)/(m(m-1))$. Taking expectations, $m(m-1)\,\mathrm{Cov} = \mathbb{E}|S|^2 - \mathbb{E}|S| - \frac{m-1}{m}(\mathbb{E}|S|)^2 = \mathrm{Var}|S| + m\bar{p}^2 - m\bar{p}$.
\end{proof}

By item 2, edge-exchangeable models need no Markov chain sampling. The samplers of Section~\ref{sec:computational_mechanics} are needed only beyond edge exchangeability. If $\mu_j \le 0$ for all $j \ge 2$, then $f$ is submodular (Proposition~\ref{prop:submodular_symmetric}), so $\mathbb{P}_f$ is positively associated (Theorem~\ref{thm:fkg}), and by item 3 the edge count is over-dispersed. Attraction can only widen the law of $|S|$.

\subsection{Law of Large Numbers and Central Limit Theorem}
\label{sec:lln_clt}
Fix $k$ and real numbers $\hat{\mu}_1, \dots, \hat{\mu}_k$, and let
\[
\mu_j = \frac{\hat{\mu}_j}{m^{j-1}}, \qquad j = 1, \dots, k.
\]
This dense scaling is of the same order as the normalization of Theorem~\ref{thm:mean_field_convexity}, since $m^{j-1} \asymp n^{2(j-1)}$. Write $\eta(\rho) = -\rho\log\rho - (1-\rho)\log(1-\rho)$, $\ell(t) = (1+e^{-t})^{-1}$, and
\[
g(\rho) = \eta(\rho) - \sum_{j=1}^{k} \frac{\hat{\mu}_j}{j!} \rho^j, \qquad \rho \in [0,1].
\]

\begin{theorem}[Law of Large Numbers for the Edge Density]
\label{thm:lln}
Let $\mathcal{M} \subset [0,1]$ be the set of global maximizers of $g$. Then $\mathcal{M} \subset (0,1)$, and for every $\delta > 0$ there is $c_\delta > 0$ with
\[
\mathbb{P}_f\big(\mathrm{dist}(|S|/m, \mathcal{M}) \ge \delta\big) \le e^{-c_\delta m} \quad \text{for all large } m.
\]
Every $\rho \in \mathcal{M}$ solves the mean-field equation
\[
\rho = \ell\Big(-\sum_{j=1}^{k} \frac{\hat{\mu}_j}{(j-1)!} \rho^{j-1}\Big),
\]
which is $\rho = \ell\big(-\frac{\partial F}{\partial x_e}(\rho\mathbf{1})\big)$ of Section~\ref{sec:gradient_mechanics} up to factors $1 + \mathcal{O}(1/m)$ in the coefficients. If $\mathcal{M} = \{\rho^*\}$, then $|S|/m \to \rho^*$ in probability. This holds in particular when
\[
\sum_{j=2}^{k} \frac{\hat{\mu}_j}{(j-2)!} \rho^{j-2} > -4 \quad \text{for all } \rho \in [0,1],
\]
because $g$ is then strictly concave.
\end{theorem}

\begin{proof}
Let $h(s) = \log\binom{m}{s} - \sum_{j} \mu_j \binom{s}{j}$, so that $w(s) = e^{h(s)}/Z_f$. Uniformly in $0 \le s \le m$, $\log\binom{m}{s} = m\,\eta(s/m) + \mathcal{O}(\log m)$, and, since $\binom{s}{j} = s^j/j! + \mathcal{O}(s^{j-1})$, also $\mu_j \binom{s}{j} = m\,\hat{\mu}_j (s/m)^j / j! + \mathcal{O}(1)$. Hence $h(s) = m\,g(s/m) + \mathcal{O}(\log m)$ uniformly. The derivative $g'(\rho) = \log\frac{1-\rho}{\rho} - \sum_j \hat{\mu}_j \rho^{j-1}/(j-1)!$ tends to $+\infty$ at $0$ and to $-\infty$ at $1$, so the maximizers are interior and satisfy $g' = 0$, which is the mean-field equation. The gradient of Section~\ref{sec:gradient_mechanics} is $\frac{\partial F}{\partial x_e}(\rho\mathbf{1}) = \sum_j \mu_j \binom{m-1}{j-1} \rho^{j-1}$, and $\mu_j \binom{m-1}{j-1} = \frac{\hat{\mu}_j}{(j-1)!}(1 + \mathcal{O}(1/m))$. By compactness, $c := \max g - \max\{g(\rho) : \mathrm{dist}(\rho, \mathcal{M}) \ge \delta\} > 0$. Taking $s_0$ the integer nearest to $m\rho^*$ for some $\rho^* \in \mathcal{M}$ gives $Z_f \ge e^{h(s_0)} \ge e^{m \max g - \mathcal{O}(\log m)}$, while the $s$ with $\mathrm{dist}(s/m, \mathcal{M}) \ge \delta$ contribute at most
\[
\sum_{s:\ \mathrm{dist}(s/m, \mathcal{M}) \ge \delta} e^{h(s)} \le (m+1)\, e^{m(\max g - c) + \mathcal{O}(\log m)}.
\]
Their probability is therefore at most $e^{-cm + \mathcal{O}(\log m)}$. Finally, $g''(\rho) = -\frac{1}{\rho(1-\rho)} - \sum_{j \ge 2} \frac{\hat{\mu}_j}{(j-2)!} \rho^{j-2}$ and $\frac{1}{\rho(1-\rho)} \ge 4$, so the stated condition gives $g'' < 0$ on $(0,1)$.
\end{proof}

\begin{corollary}[Edge Density for $k = 2$]
\label{prop:edge_density}
Let $k=2$, let $\mu_1 \in \mathbb{R}$ be fixed, and let $\mu_2 = \hat{\mu}_2 / m$ with $\hat{\mu}_2 > -4$. Then $|S|/m \to \rho^*$ in probability, where $\rho^* \in (0,1)$ is the unique solution of
\[
\rho = \ell\big(-\mu_1 - \hat{\mu}_2 \rho\big).
\]
This is the mean-field equation $\rho = \ell\big(-\frac{\partial F}{\partial x_e}(\rho\mathbf{1})\big)$ of Section~\ref{sec:ergm_degeneracy_avoidance}, up to a factor $(m-1)/m$ in the coupling.
\end{corollary}

\begin{proof}
This is Theorem~\ref{thm:lln} with $k = 2$, where the sufficient condition reads $\hat{\mu}_2 > -4$. For the last statement, $\frac{\partial F}{\partial x_e}(\rho \mathbf{1}) = \mu_1 + \mu_2 (m-1) \rho$.
\end{proof}

When $\hat{\mu}_2 < -4$ (strong attraction), $g$ need not be concave. For example, at $\mu_1 = -\hat{\mu}_2 / 2$ the function $g$ is symmetric about $\rho = \frac{1}{2}$ and has two maxima, so the edge density has two coexisting values and jumps as $\mu_1$ crosses this point (a first-order transition in the density). More generally, whenever $\mathcal{M} = \{\rho_1, \rho_2\}$ has two points, Theorem~\ref{thm:lln} shows that the model is asymptotically supported on two dense phases of $G(n,M)$ type. Figure~\ref{fig:mixture_k3} shows a third-order example, with $\mu_2 = 0$ and an attractive coefficient $\hat{\mu}_3 = -12$. Here $g$ has two local maxima for $\mu_1$ between about $1.36$ and $2.66$, and they are equal at $\mu_1^c \approx 1.8686$, with $\mathcal{M} = \{0.150, 0.980\}$. All curves in the figure are computed exactly from $w$ (script \texttt{code/paper-1/exact\_mixture.py}). The mean density at $n = 30$, $100$ and $300$ already follows the limit $\rho^*(\mu_1)$ and its jump at $\mu_1^c$.

\begin{figure}[h!]
\centering
\includegraphics[width=\textwidth]{figures/fig_mixture_k3.pdf}
\caption{An edge-exchangeable model with $k = 3$, $\mu_2 = 0$ and $\mu_3 = -12/m^2$. (a) and (b): exact law of $|S|/m$ for $n = 100$, zoomed on the sparse and the dense mode, for the three values of $\mu_1$ at which the dense phase ($|S| \ge m/2$) carries probability $0.9$, $0.5$ and $0.1$. A change of $\mu_1$ by about $10^{-3}$ moves most of the mass from one mode to the other. (c): exact mean density $\mathbb{E}|S|/m$ for $n = 30, 100, 300$ near $\mu_1^c \approx 1.8686$, and the limit $\rho^*(\mu_1)$ of Theorem~\ref{thm:lln}, which jumps at $\mu_1^c$.}
\label{fig:mixture_k3}
\end{figure}

\begin{theorem}[Central Limit Theorem for the Edge Count]
\label{thm:clt}
In the setting of Theorem~\ref{thm:lln}, suppose $\mathcal{M} = \{\rho^*\}$ and $g''(\rho^*) < 0$, and let
\[
\frac{1}{\sigma^2} = -g''(\rho^*) = \frac{1}{\rho^*(1-\rho^*)} + \sum_{j=2}^{k} \frac{\hat{\mu}_j}{(j-2)!} (\rho^*)^{j-2}.
\]
Then $\mathbb{E}|S|/m \to \rho^*$, and $(|S| - \mathbb{E}|S|)/\sqrt{m}$ converges in distribution to $N(0, \sigma^2)$, with convergence of all moments. In particular $\mathrm{Var}|S|/m \to \sigma^2$, and $m\,\mathrm{Cov}(\mathbf{1}_{e \in S}, \mathbf{1}_{e' \in S}) \to \sigma^2 - \rho^*(1-\rho^*)$ for $e \neq e'$.
\end{theorem}

\begin{proof}
With $h$ as in the proof of Theorem~\ref{thm:lln}, the second differences are exact: $h(s+1) - 2h(s) + h(s-1) = \log\frac{s(m-s)}{(s+1)(m-s+1)} - \sum_{j \ge 2} \mu_j \binom{s-1}{j-2}$. For $s/m$ in a compact subset of $(0,1)$ this equals $g''(s/m)/m + \mathcal{O}(1/m^2)$ uniformly. Choose $\delta > 0$ with $g'' \le g''(\rho^*)/2$ on $[\rho^* - \delta, \rho^* + \delta]$. On $I = [m(\rho^* - \delta), m(\rho^* + \delta)]$ the sequence $h$ is then concave with second differences at most $-c/m$, $c > 0$. Let $s_0$ maximize $h$ on $I$. By Theorem~\ref{thm:lln}, the mass outside $I$ is exponentially small, and $s_0/m \to \rho^*$ because $\delta$ is arbitrary. Concavity gives $|h(s_0 + 1) - h(s_0)| = \mathcal{O}(1/m)$, hence $h(s_0 + x\sqrt{m}) - h(s_0) = -x^2/(2\sigma^2) + o(1)$ uniformly for $x$ in compact sets, and $h(s) - h(s_0) \le -c(s - s_0)^2/(2m) + \mathcal{O}(|s - s_0|/m)$ on $I$. The first estimate gives convergence of the law of $(|S| - s_0)/\sqrt{m}$ to $N(0, \sigma^2)$ (a Riemann sum for the Gaussian density). The second, together with the exponential bound outside $I$, gives uniformly bounded moments of every order, hence convergence of all moments. In particular $\mathbb{E}|S| - s_0 = o(\sqrt{m})$, which allows recentring at $\mathbb{E}|S|$. The covariance limit follows from Proposition~\ref{prop:exact_computation}, item 3.
\end{proof}

For $G(n,p)$, $\sigma^2 = \rho^*(1-\rho^*)$ is the binomial value. Attractive higher-order coefficients, which make the sum in the formula for $1/\sigma^2$ negative, increase the fluctuations of the edge count and correlate the edges positively. Repulsive ones decrease the fluctuations and correlate the edges negatively.

\subsection{Transfer of Graph Properties}
\label{sec:transfer}
Because $\mathbb{P}_f$ is a mixture of $G(n,M)$ models, threshold results for $G(n,M)$ transfer to edge-exchangeable models, averaged over the law of the edge count.

\begin{theorem}[Transfer Principle]
\label{thm:transfer}
For each $n$, let $\mathbb{P}_f$ be as in Theorem~\ref{thm:gnm_mixture} and let $\mathcal{A}_n$ be an increasing graph property on $n$ vertices. Let $M_n: \mathbb{R} \to \{0, \dots, m\}$ be non-decreasing and suppose that $\mathbb{P}(G(n, M_n(x)) \in \mathcal{A}_n) \to \varphi(x)$ for every $x$, with $\varphi$ continuous. Suppose further that the rescaled edge count converges in law to a random variable $X$, in the sense that $\mathbb{P}_f(|S| \le M_n(x)) \to \mathbb{P}(X \le x)$ at every continuity point $x$ of the distribution function of $X$. Then
\[
\mathbb{P}_f(S \in \mathcal{A}_n) \to \mathbb{E}\,\varphi(X).
\]
\end{theorem}

\begin{proof}
Adding a uniformly random new edge to $G(n,s)$ gives $G(n,s+1)$, so $s \mapsto a_n(s) := \mathbb{P}(G(n,s) \in \mathcal{A}_n)$ is non-decreasing, and so is $\varphi$. By Theorem~\ref{thm:gnm_mixture}, $\mathbb{P}_f(S \in \mathcal{A}_n) = \sum_{s} w(s)\, a_n(s)$. Fix $\varepsilon > 0$ and continuity points $x_0 < \dots < x_r$ of the distribution function $F$ of $X$, with $F(x_0) < \varepsilon$, $1 - F(x_r) < \varepsilon$ and $\varphi(x_i) - \varphi(x_{i-1}) < \varepsilon$. Split the sum into $s \le M_n(x_0)$, the bands $M_n(x_{i-1}) < s \le M_n(x_i)$, and $s > M_n(x_r)$. On the $i$-th band, $a_n(M_n(x_{i-1})) \le a_n(s) \le a_n(M_n(x_i))$. Letting $n \to \infty$, the sum is at least $\sum_i (F(x_i) - F(x_{i-1}))\varphi(x_{i-1}) - \varepsilon$ and at most $\sum_i (F(x_i) - F(x_{i-1}))\varphi(x_i) + 2\varepsilon$ in the limit. Both bounds are within $3\varepsilon$ of $\mathbb{E}\,\varphi(X)$, because $0 \le \varphi \le 1$ and $\varphi$ varies by less than $\varepsilon$ on each band.
\end{proof}

\begin{corollary}[Giant Component]
\label{prop:shifted_percolation}
In the setting of Theorem~\ref{thm:gnm_mixture}, suppose the mean degree $2|S|/n$ converges in probability to a constant $c \ge 0$ as $n \to \infty$. Then the largest component $C_{\max}$ satisfies $|C_{\max}|/n \to \beta(c)$ in probability, where $\beta(c)$ is the largest solution of $\beta = 1 - e^{-c\beta}$. In particular a giant component exists if and only if $c > 1$, exactly as for $G(n,p)$.
\end{corollary}

\begin{proof}
Conditional on $|S| = s$, the graph is $G(n,s)$, for which $|C_{\max}|/n \to \beta(c)$ whenever $2s/n \to c$ \cite{erdos1959,bollobas2001}. Since $|C_{\max}|$ is monotone in the edge set, $G(n,s)$ can be coupled between $G(n, s_-)$ and $G(n, s_+)$ with $2 s_\pm / n \to c \pm \varepsilon$; letting $\varepsilon \to 0$ and using continuity of $\beta$ gives the claim.
\end{proof}

\begin{corollary}[Connectivity]
\label{cor:connectivity}
In the setting of Theorem~\ref{thm:gnm_mixture}, suppose $2|S|/n - \log n$ converges in law to a random variable $X$. Then
\[
\mathbb{P}_f(S \text{ is connected}) \to \mathbb{E}\big[\exp(-e^{-X})\big].
\]
In particular, if $2|S|/n - \log n \to c$ in probability, the limit is $\exp(-e^{-c})$, as for $G(n,M)$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:transfer} with $M_n(x) = \lfloor n(\log n + x)/2 \rfloor$ and the theorem of Erd\H{o}s and R\'enyi that $\mathbb{P}(G(n, M_n(x)) \text{ is connected}) \to \exp(-e^{-x})$ \cite{erdos1959,bollobas2001}.
\end{proof}

The same argument applies to every increasing property with a known $G(n,M)$ threshold, such as the existence of a perfect matching or of a Hamilton cycle \cite{bollobas2001}. In the coexistence regime of Section~\ref{sec:lln_clt}, where $X$ has two atoms, the limit is a genuine average of the two phases.

\subsection{Sparse Scaling}
\label{sec:branching_process}
By Corollary~\ref{prop:shifted_percolation}, under full edge-exchangeability M\"obius coupling cannot move the percolation threshold expressed in the mean degree. It acts only through the law of the edge count, that is, through the relation between the coefficients $\mu_j$ and the edge density. Under the dense scaling of Section~\ref{sec:lln_clt} the mean degree is of order $n$, so those models are far above the percolation threshold.

Reaching the threshold requires $\rho^* \sim 1/n$, that is $\mu_1 = \log n + \mathcal{O}(1)$; then $\hat{\mu}_2 \rho^* \to 0$, and the pairwise term has no effect on the threshold at this scale. A coupling that does act near the threshold must be of order $1/n$. For instance, with a repulsive coupling $\mu_2 = \hat{\mu}_2 / n$, $\hat{\mu}_2 \ge 0$, the sequence $\log w(s)$ is concave and its mode satisfies $\log\frac{m-s}{s} = \mu_1 + \hat{\mu}_2 s / n$ up to $\mathcal{O}(1/n)$, so the critical mean degree $c = 1$ is reached at $\mu_1 \approx \log(n-2) - \hat{\mu}_2 / 2$ instead of $\log(n-2)$. The threshold in the mean degree is still $c = 1$. An attractive coupling of this size ($\hat{\mu}_2 < 0$) is degenerate: the term $|\hat{\mu}_2| s^2 / (2n)$ grows like $n^3$ at $s \approx m$, so $w$ puts almost all its mass on near-complete graphs, and a sparse mode survives only as a metastable state.

\subsection{Local Motif Effects: Exact Conditional Odds}
\label{sec:wedge_catalysis}
Local motif formation is governed by the conditional law of one edge given all others, which the Gibbs form gives exactly.

\begin{theorem}[Conditional Edge Odds and Triangle Catalysis]
\label{thm:triangle_catalysis}
For any normalized $f$, any edge $e$ and any $S \subseteq E^* \setminus \{e\}$,
\[
\frac{\mathbb{P}_f(e \in S' \mid S' \setminus \{e\} = S)}{\mathbb{P}_f(e \notin S' \mid S' \setminus \{e\} = S)} = \exp\big(-\Delta_e f(S)\big), \qquad \Delta_e f(S) = f(S \cup \{e\}) - f(S) = \sum_{R \subseteq S} \mu(R \cup \{e\}).
\]
If $f$ is $G_{\text{induced}}$-invariant of order at most $k$, then $\Delta_e f(S) = \sum_{j=1}^{k} \sum_{\mathcal{O} \in \Omega_j(S_n)} \mu_{\mathcal{O}}\, N_{\mathcal{O}}(e, S)$, where $N_{\mathcal{O}}(e,S)$ is the number of subgraphs $T \ni e$ in orbit $\mathcal{O}$ with $T \subseteq S \cup \{e\}$. In particular, for $k \ge 3$, holding the counts of the other orbits fixed, each triangle that $e$ closes multiplies the odds of $e$ by $\exp(-\mu_{K_3})$; an attractive triangle coefficient $\mu_{K_3} < 0$ raises the probability of triangle closure.
\end{theorem}

\begin{proof}
The two conditional probabilities are proportional to $\exp(-f(S \cup \{e\}))$ and $\exp(-f(S))$, which gives the ratio. The M\"obius expansion gives $\Delta_e f(S) = \sum_{T \subseteq S \cup \{e\},\, e \in T} \mu(T)$, and grouping the subsets $T$ by orbit gives the second formula. The triangles $T \ni e$ contained in $S \cup \{e\}$ are exactly the triangles closed by $e$, so they enter through the term $\mu_{K_3} N_{K_3}(e,S)$.
\end{proof}

Under full edge-exchangeability, $\Delta_e f(S)$ depends only on $|S|$, and by Theorem~\ref{thm:gnm_mixture} the clustering of $\mathbb{P}_f$ at a given edge count is exactly that of $G(n,M)$. Triangle catalysis is therefore a property of the vertex-induced model only.

\subsection{Degree Variance}
\label{sec:degree_variance}

\begin{proposition}[Degree Variance Modulation]
\label{prop:degree_variance}
In the setting of Theorem~\ref{thm:gnm_mixture}, let $\bar{p} = \mathbb{E}|S|/m$. For every vertex $v$, $\mathbb{E}[d_v] = (n-1)\bar{p}$ and
\[
\mathrm{Var}(d_v) = (n-1)\bar{p}(1-\bar{p}) + \frac{4}{n(n+1)} \Big( \mathrm{Var}|S| - m \bar{p}(1-\bar{p}) \Big).
\]
The degree is over-dispersed relative to the binomial law of $G(n,\bar{p})$ exactly when $|S|$ is over-dispersed relative to $\mathrm{Bin}(m, \bar{p})$.
\end{proposition}

\begin{proof}
Given $|S| = s$, $d_v$ counts the edges at $v$ among $s$ edges drawn without replacement from $m$, of which $n-1$ are incident to $v$. It is hypergeometric with mean $(n-1)s/m = 2s/n$ and variance $s \cdot \frac{2}{n}(1 - \frac{2}{n}) \frac{m-s}{m-1}$. By the law of total variance, with $\mathbb{E}[s(m-s)] = m\,\mathbb{E}|S| - (\mathbb{E}|S|)^2 - \mathrm{Var}|S|$,
\[
\mathrm{Var}(d_v) = \frac{2(n-2)}{n^2 (m-1)} \Big( m^2 \bar{p}(1-\bar{p}) - \mathrm{Var}|S| \Big) + \frac{4}{n^2}\, \mathrm{Var}|S|.
\]
Using $m - 1 = (n-2)(n+1)/2$, the first coefficient is $\frac{4}{n^2(n+1)}$, and $\frac{4 m}{n^2(n+1)} = \frac{2(n-1)}{n(n+1)}$. Collecting terms gives $(n-1)\bar{p}(1-\bar{p}) + \big(\frac{4}{n^2} - \frac{4}{n^2(n+1)}\big)\big(\mathrm{Var}|S| - m\bar{p}(1-\bar{p})\big)$, and $\frac{4}{n^2} - \frac{4}{n^2(n+1)} = \frac{4}{n(n+1)}$.
\end{proof}

Under the dense scaling of Section~\ref{sec:lln_clt}, Theorem~\ref{thm:clt} gives $\mathrm{Var}|S|/m \to \sigma^2$ and $\bar{p} \to \rho^*$, so $\mathrm{Var}(d_v) = (n-1)\bar{p}(1-\bar{p}) + 2\big(\sigma^2 - \rho^*(1-\rho^*)\big) + o(1)$. For $k = 2$, $\sigma^2 = \rho^*(1-\rho^*) / \big(1 + \hat{\mu}_2 \rho^*(1-\rho^*)\big)$. Attractive coupling ($\hat{\mu}_2 < 0$) therefore over-disperses the degrees and repulsive coupling ($\hat{\mu}_2 > 0$) under-disperses them, by an amount of order one against a binomial variance of order $n$.

%		SECTION 8
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\section{Computational Mechanics and Numerical Validation}
\label{sec:computational_mechanics}

\subsection{Orbit-Aware Metropolis-Hastings Sampling}
\label{sec:mh_sampling}
Direct evaluation of the Gibbs measure $P(S) = \frac{1}{Z} \exp(-f(S))$ over the Boolean lattice $2^{E^*}$ requires computing $Z = \sum_{S \subseteq E^*} \exp(-f(S))$, which is computationally intractable for large $n$. However, Markov Chain Monte Carlo (MCMC) sampling via single-edge flip Metropolis-Hastings transitions bypasses $Z$ by evaluating marginal potential differences.

\begin{proposition}[Local Update Complexity]
\label{prop:local_update_complexity}
Let $e = \{u,v\} \in E^*$ be a target edge, and let $S \subseteq E^*$ be the current state. The marginal potential difference $\Delta_e f(S) = f(S \cup \{e\}) - f(S \setminus \{e\})$ under $G_{\text{induced}} \cong S_n$ symmetry reduces to evaluating local subgraph counts:
\[
\Delta_e f(S) = \mu_1 + \sum_{r=2}^{k} \sum_{\mathcal{O} \in \Omega_r(e)} \mu_{\mathcal{O}} \cdot N_{\mathcal{O}}(e, S)
\]
where $\Omega_r(e)$ denotes the set of $r$-edge isomorphism orbits containing $e$, and $N_{\mathcal{O}}(e, S)$ is the number of subgraphs in orbit $\mathcal{O}$ formed by $e$ together with edges in $S$. Direct enumeration evaluates $\Delta_e f(S)$ with $\mathcal{O}(m^{k-1})$ operations. For every orbit whose graph is connected, $N_{\mathcal{O}}(e,S)$ can be computed with $\mathcal{O}(\Delta^{k-1}) \subseteq \mathcal{O}(n^{k-1})$ operations, where $\Delta$ is the maximum degree of $(V,S)$.
\end{proposition}

\begin{proof}
By M\"obius expansion, $f(S \cup \{e\}) - f(S \setminus \{e\}) = \sum_{T \subseteq S \cup \{e\}, e \in T} \mu(T)$. Under $G_{\text{induced}}$ symmetry, M\"obius coefficients depend only on the isomorphism orbit of $T$, which gives the formula. Each $T$ is $e$ together with a set $T' \subseteq S \setminus \{e\}$ of at most $k-1$ edges, and there are $\mathcal{O}(m^{k-1})$ such sets. If the orbit graph is connected, $T$ can be built from $e$ by adding one edge at a time, each new edge sharing a vertex with the at most $2k$ vertices already reached. Each step has at most $2k\Delta$ choices, so all such $T$ are listed with $\mathcal{O}((2k\Delta)^{k-1}) = \mathcal{O}(\Delta^{k-1})$ operations for fixed $k$. Orbits with several components, such as disjoint edge pairs, are not local in this sense; their counts can be obtained from global subgraph counts maintained under single-edge updates, and we do not analyse that cost here.
\end{proof}

The Metropolis-Hastings transition probability for proposing update $S \to S \Delta \{e\}$ for an edge state is given by:
\[
A(S \to S \Delta \{e\}) = \min\left(1, \exp\left( (-1)^{\mathbf{1}_{e \notin S}} \Delta_e f(S) \right)\right)
\]

\subsection{Numerical Experiments}
\label{sec:percolation_validation}
All numbers in this subsection are produced by the scripts in \texttt{code/paper-1} of the accompanying repository (\texttt{python run\_experiments.py}, fixed random seed), which also write every table below as a CSV file. Edge-exchangeable models are sampled exactly through Theorem~\ref{thm:gnm_mixture}: draw $|S|$ from $w$, then a uniform graph with $|S|$ edges. Vertex-induced models are sampled with the Metropolis--Hastings chain above.

\paragraph{Percolation (Corollary~\ref{prop:shifted_percolation}).}
We take $k = 2$ with the repulsive pairwise coupling $\mu_2 = \hat{\mu}_2 / n$, $\hat{\mu}_2 \in \{0, 1, 2, 4\}$, and $n \in \{500, 2000, 8000\}$. For each $(n, \hat{\mu}_2)$ we scan $41$ values of $\mu_1$ in a window of width $2$ around the predicted critical value $\log(n-2) - \hat{\mu}_2/2$, with $200$ independent graphs per value. Figure~\ref{fig:percolation} plots $|C_{\max}|/n$ against the mean degree $2|S|/n$ for $n = 8000$: all four couplings fall on the single curve $\beta(c)$, as the corollary predicts. Table~\ref{tab:percolation} compares the predicted critical $\mu_1$ with the exact value at which $\mathbb{E}[2|S|/n] = 1$ (computed from $w$) and with the peak of the susceptibility $\chi = n\,\mathrm{Var}(|C_{\max}|/n)$. The predicted and exact values agree to within $0.002$. The susceptibility peaks at a mean degree slightly above $1$ that is the same for all couplings at a given $n$ and decreases with $n$ ($1.22$--$1.26$, $1.11$--$1.14$, $1.08$--$1.11$), the usual finite-size shift of the Erd\H{o}s--R\'enyi transition.

\begin{figure}[h!]
\centering
\includegraphics[width=0.62\textwidth]{figures/fig_percolation.pdf}
\caption{Largest component fraction against mean degree, $n = 8000$, $\mu_2 = \hat{\mu}_2/n$. The solid curve is $\beta(c)$.}
\label{fig:percolation}
\end{figure}

\begin{table}[h!]
\centering
\small
\caption{Critical $\mu_1$ for $k=2$, $\mu_2 = \hat{\mu}_2/n$: asymptotic prediction, exact value of $\mathbb{E}[2|S|/n] = 1$, and susceptibility peak (with the mean degree there).}
\label{tab:percolation}
\begin{tabular}{rrcccc}
\hline
$n$ & $\hat{\mu}_2$ & $\log(n-2) - \hat{\mu}_2/2$ & exact & $\chi$ peak & mean degree at peak \\
\hline
500 & 0 & 6.211 & 6.211 & 6.011 & 1.223 \\
500 & 1 & 5.711 & 5.711 & 5.361 & 1.250 \\
500 & 2 & 5.211 & 5.212 & 4.761 & 1.235 \\
500 & 4 & 4.211 & 4.213 & 3.461 & 1.258 \\
2000 & 0 & 7.600 & 7.600 & 7.500 & 1.106 \\
2000 & 1 & 7.100 & 7.100 & 6.900 & 1.137 \\
2000 & 2 & 6.600 & 6.600 & 6.350 & 1.130 \\
2000 & 4 & 5.600 & 5.601 & 5.250 & 1.121 \\
8000 & 0 & 8.987 & 8.987 & 8.887 & 1.105 \\
8000 & 1 & 8.487 & 8.487 & 8.337 & 1.104 \\
8000 & 2 & 7.987 & 7.987 & 7.787 & 1.103 \\
8000 & 4 & 6.987 & 6.987 & 6.737 & 1.083 \\
\hline
\end{tabular}
\end{table}

\paragraph{Density transitions (Proposition~\ref{prop:edge_density}).}
Figure~\ref{fig:density} shows the exact law of $|S|/m$ for $n = 100$, $\mu_2 = \hat{\mu}_2/m$ and $\mu_1 = -\hat{\mu}_2 (m-1)/(2m)$, which makes the law symmetric about $\frac{1}{2}$. For $\hat{\mu}_2 = -2$ it is concentrated at $\rho = 0.5$. At $\hat{\mu}_2 = -4$ it is flat-topped (two shallow modes at $0.488$ and $0.512$), and for $\hat{\mu}_2 = -6$ it is bimodal with modes at $0.071$ and $0.929$: the two coexisting densities of the first-order transition described after Proposition~\ref{prop:edge_density}.

\begin{figure}[h!]
\centering
\includegraphics[width=0.62\textwidth]{figures/fig_density.pdf}
\caption{Exact law of the edge density for $n = 100$ under attractive pairwise coupling $\mu_2 = \hat{\mu}_2/m$.}
\label{fig:density}
\end{figure}

\paragraph{Degree variance (Proposition~\ref{prop:degree_variance}).}
For $n = 200$, $\mu_1 = 0$ and $\mu_2 = \hat{\mu}_2/m$, Table~\ref{tab:degree_variance} compares the binomial variance of $G(n,\bar{p})$, the exact formula, its Laplace approximation, and the variance measured over $4000$ sampled graphs (averaged over vertices). The exact and Laplace values agree to three decimals, and the simulated values agree with the exact ones to within the sampling error (about $0.2$). Under density scaling the effect of the coupling on the degree variance is small, of relative order $1/n$, with the sign predicted by the proposition.

\begin{table}[h!]
\centering
\small
\caption{Degree variance for $n = 200$, $\mu_1 = 0$, $\mu_2 = \hat{\mu}_2/m$.}
\label{tab:degree_variance}
\begin{tabular}{rccccc}
\hline
$\hat{\mu}_2$ & $\bar{p}$ & binomial & exact & Laplace & simulated \\
\hline
$-3.5$ & 0.9672 & 6.306 & 6.314 & 6.314 & 6.315 \\
$-2$ & 0.8439 & 26.211 & 26.304 & 26.304 & 26.352 \\
$-1$ & 0.6590 & 44.717 & 44.846 & 44.846 & 44.762 \\
$0$ & 0.5000 & 49.750 & 49.750 & 49.750 & 49.631 \\
$1$ & 0.4011 & 47.802 & 47.710 & 47.710 & 47.725 \\
$2$ & 0.3374 & 44.490 & 44.353 & 44.353 & 44.488 \\
$4$ & 0.2607 & 38.350 & 38.184 & 38.184 & 38.203 \\
\hline
\end{tabular}
\end{table}

\paragraph{Triangle closure and metastability (Theorem~\ref{thm:triangle_catalysis}).}
We sample the $G_{\text{induced}}$-invariant model $f(S) = \mu_1 |S| + \mu_{K_3} N_{K_3}(S)$ on $n = 100$ vertices with $\mu_1 = \log 19$ (edge density $0.05$ when $\mu_{K_3} = 0$), using $4$ chains of $200$ burn-in and $600$ measured sweeps ($1$ sweep $= m$ proposals), started from the empty graph and, separately, from $K_n$. Table~\ref{tab:triangles} reports the density and the clustering coefficient $C_3 = 3N_{K_3}/N_{\text{wedge}}$, together with the global maximizer of the mean-field free energy $m\,\eta(\rho) - \mu_1 m \rho - \mu_{K_3}\binom{n}{3}\rho^3$.

\begin{table}[h!]
\centering
\small
\caption{Edge + triangle model, $n = 100$, $\mu_1 = \log 19$: density and clustering (mean $\pm$ s.d. over samples) by starting state.}
\label{tab:triangles}
\begin{tabular}{rcccc}
\hline
$\mu_{K_3}$ & mean-field global density & start & density & $C_3$ \\
\hline
$0$ & 0.050 & empty & $0.0500 \pm 0.0031$ & $0.050 \pm 0.011$ \\
$-0.05$ & 0.051 & empty & $0.0506 \pm 0.0032$ & $0.053 \pm 0.011$ \\
$-0.1$ & 0.999 & empty & $0.0515 \pm 0.0033$ & $0.056 \pm 0.012$ \\
 & & $K_n$ & $0.9989 \pm 0.0005$ & $0.999 \pm 0.001$ \\
$-0.25$ & 1.000 & empty & $0.0539 \pm 0.0034$ & $0.068 \pm 0.012$ \\
 & & $K_n$ & $1.0000$ & $1.000$ \\
$-0.5$ & 1.000 & empty & $0.0644 \pm 0.0050$ & $0.104 \pm 0.015$ \\
 & & $K_n$ & $1.0000$ & $1.000$ \\
$-0.75$ & 1.000 & empty & $1.0000$ & $1.000$ \\
\hline
\end{tabular}
\end{table}

For $\mu_{K_3} \in \{0, -0.05\}$ both starts give the same sparse state. From $\mu_{K_3} = -0.1$ on, the free energy is minimized near the complete graph, and chains started from $K_n$ stay there, while chains started from the empty graph remain in a sparse state in which clustering rises from $0.050$ to $0.104$ at nearly unchanged density. These sparse states are metastable: at $\mu_{K_3} = -0.75$ the chain from the empty graph collapses to $K_n$ within the burn-in. This is the classical degeneracy of unscaled triangle potentials \cite{handcock2003,chatterjee2013}, and it shows that triangle catalysis at sparse densities and $\mathcal{O}(1)$ coefficients occurs only in metastable states. Along the chains we also recorded, for $50$ random pairs per sweep, whether the pair is an edge and how many triangles it closes. The empirical conditional log-odds agree with $-\mu_1 - \mu_{K_3} t$ from Theorem~\ref{thm:triangle_catalysis} to within $0.05$ in $13$ of the $16$ cells with at least $500$ observations and to within $0.25$ in all of them; the CSV output lists each cell with its naive standard error, which ignores autocorrelation along the chain.

%    SECTION 9
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\section{Certified Results}
\label{sec:certified}

The finite results of this paper are checked at two levels beyond the written proofs. Sixteen statements are formally verified in the proof assistant Lean~4, and the orbit counts and several exact identities are certified by exhaustive computation in exact arithmetic. This section lists what is covered and what is not. The Lean development and the scripts are archived together on Zenodo (DOI \texttt{10.5281/zenodo.25101146}).

\subsection{Formal Verification in Lean}
\label{sec:lean}

The Lean development is available at \texttt{github.com/\allowbreak janroxy/\allowbreak k-order-\allowbreak random-\allowbreak graphs-\allowbreak lean}. It uses Lean and Mathlib in version \texttt{v4.35.0-rc2}. It follows the layout of the Palomar registry. The file \texttt{Challenge.lean} contains the definitions and the statements only, so that a reader can audit them without reading any proof. The file \texttt{Solution.lean} restates them and proves them. The tool Comparator checks that every proved statement is exactly the corresponding statement of \texttt{Challenge.lean} and that the proofs use only the three standard axioms of Lean (propositional extensionality, the axiom of choice and quotient soundness).

All statements are proved for an arbitrary finite ground set $E$ in place of the edge set of $K_n$. This includes the setting of the paper, with $E$ the edges of $K_n$ and $S_n$ acting through its induced permutations. The energy convention is the one of Definition~\ref{def:gibbs}, $P_f(S) = e^{-f(S)}/Z_f$. Table~\ref{tab:lean} lists the correspondence.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}p{0.52\textwidth}l@{}}
\hline
Result in the paper & Lean declaration \\
\hline
M\"obius inversion and uniqueness (Section~\ref{sec:mobius_inversion}) & \texttt{mobius\_inversion}, \texttt{mobius\_unique} \\
Gibbs representation of full-support laws (Section~\ref{sec:gibbs_definition}) & \texttt{gibbs\_representation} \\
Order one is edge independence (Proposition~\ref{prop:er_baseline}) & \texttt{hasOrderAtMost\_one\_iff\_independent} \\
Invariance of M\"obius coefficients (Lemma~\ref{lem:mobius_invariance}) & \texttt{isInvariant\_iff\_mobius} \\
Edge-exchangeable support collapse (Lemma~\ref{lem:support_collapse}) & \texttt{edgeExchangeable\_collapse} \\
Topological blindness (Theorem~\ref{thm:topological_blindness}) & \texttt{isInvariant\_top\_iff} \\
Symmetric submodularity criterion (Proposition~\ref{prop:submodular_symmetric}) & \texttt{isSubmodular\_symmetric\_iff} \\
FKG lattice condition and positive association (Theorem~\ref{thm:fkg}) & \texttt{isSubmodular\_iff\_fkgLattice}, \\
 & \texttt{fkg\_positive\_association} \\
Shapley value from M\"obius coefficients (Theorem~\ref{thm:shapley}) & \texttt{shapley\_eq\_sum\_mobius} \\
Mixtures of $G(n,M)$ (Theorem~\ref{thm:gnm_mixture}) & \texttt{mixture\_representation} \\
Forward differences and polynomial order (Theorem~\ref{thm:gnm_converse}) & \texttt{mobius\_ofCard}, \\
 & \texttt{hasOrderAtMost\_ofCard\_iff} \\
Pair covariance identity (Proposition~\ref{prop:exact_computation}) & \texttt{edge\_covariance} \\
Conditional edge odds (Theorem~\ref{thm:triangle_catalysis}) & \texttt{conditional\_odds} \\
\hline
\end{tabular}
\caption{Results of the paper verified in Lean, with the name of the Lean declaration (namespace \texttt{KOrderRandomGraphs}).}
\label{tab:lean}
\end{table}

\subsection{Exact Computational Certificates}
\label{sec:scripts}

The scripts in \texttt{code/paper-1} of the paper's repository certify the following by exhaustive computation.
\begin{itemize}
\item \texttt{orbit\_dimensions.py} enumerates every $j$-edge subset of $K_n$ for $n \le 8$ and $j \le 4$ and reduces it to a canonical form up to isomorphism. It produces the orbit counts of Table~\ref{tab:dims_small_n} and the orbit sizes of Table~\ref{tab:orbits_k3}.
\item \texttt{exact\_checks.py} enumerates every graph on $n \le 5$ labelled vertices and checks, in exact rational arithmetic, the mixture representation and its converse, the edge marginals and covariance identity of Proposition~\ref{prop:exact_computation}, the degree-variance identity of Proposition~\ref{prop:degree_variance}, the conditional odds of Theorem~\ref{thm:triangle_catalysis} for a triangle model, and the FKG lattice condition for an attractive model. It also compares the symmetric submodularity criterion with a brute-force test of submodularity on $300$ random models with $|E| = 6$.
\end{itemize}
These checks cover particular instances, so they complement the proofs but do not replace them. The curves of Figure~\ref{fig:mixture_k3} are computed exactly from the weights $w$ by \texttt{exact\_mixture.py}, and the experiments of Section~\ref{sec:percolation_validation} are numerical illustrations, not certificates.

\subsection{Results Not Formally Verified}

The asymptotic results of Section~\ref{sec:phase_transitions} (Theorems~\ref{thm:lln}, \ref{thm:clt} and~\ref{thm:transfer} with their corollaries, and the sparse scaling of Section~\ref{sec:branching_process}), the mean-field analysis of Section~\ref{sec:max_entropy_degeneracy}, the multilinear Hessian results of Section~\ref{sec:hessian_curvature}, and the subgraph-count representation of Theorem~\ref{thm:canonical_orbit} with its dimension count rely on the proofs written in this paper only. Formalizing them would require a theory of graphs up to isomorphism and of limit theorems that goes beyond the present development.

\section{Discussion and Conclusion}
\label{sec:discussion_conclusion}

\subsection{Synthesis of Main Contributions}
This work has established a unified mathematical framework bridging statistical mechanics over Boolean hypercubes $2^{E^*}$, variational mean-field theory, and polynomial-time cooperative game theory on edge networks $(E^*, f)$. By applying Jaynes' Maximum Entropy principle under $k$-order M\"obius interaction constraints, we constructed the canonical, least-biased Gibbs distribution over graph configurations without imposing ad-hoc structural dependencies.

On the question of ERGM degeneracy, we proved that normalizing the M\"obius interaction coefficients according to the density scale $|\mu(T)| \le C / n^{2(|T|-1)}$ bounds the spectral norm of the energy Hessian by $\frac{\sqrt{e}}{2} C$, uniformly in $n$. For $C < 4$ this makes the mean-field free energy strictly convex, so the mean-field approximation has a single phase. For edge-exchangeable models the exact theory of Section~\ref{sec:phase_transitions} confirms this picture for $\mathbb{P}_f$ itself. For general $k$-order random graphs, turning it into statements about the exact Gibbs measure and its samplers, as known for weakly coupled ERGMs \cite{bhamidi2011}, remains to be done.

\subsection{Game-Theoretic Allocation and Higher-Order Edge Centrality}
From the perspective of cooperative network games, restricting interaction fields to order $k$ removes the exponential cost of the Shapley value, which in general sums over $m!$ orderings or $2^{m-1}$ coalitions of edges. For a $k$-order game it costs $\mathcal{O}(m^{k-1})$ per edge, and under symmetry it reduces to the closed form $f(E^*)/m$.

The gradient of the multilinear extension defines the multilinear marginal index $\mathcal{M}_e(p) = \frac{\partial F}{\partial x_e}(p \mathbf{1})$, the expected energy change from adding $e$ when the other edges are independent with probability $p$. Under either symmetry it takes the same value on every edge. For non-symmetric $k$-order models it becomes an edge-level centrality that decomposes into contributions of the motifs containing $e$, linking game-theoretic cost sharing to local motif geometry.

\subsection{Symmetry Hierarchy and Physical Phase Boundaries}
The symmetry hierarchy of Section~\ref{sec:k_order} (Table~\ref{tab:symmetry_hierarchy}) separates what the two symmetric classes can express. Full edge-exchangeability is an isotropic baseline that is topologically blind (Theorem~\ref{thm:topological_blindness}). Vertex symmetry restores sensitivity to shape through the subgraph counts of Theorem~\ref{thm:canonical_orbit}, with a number of parameters that does not grow with $n$.
Under full edge-exchangeability the model is an exact mixture of $G(n,M)$ models (Theorem~\ref{thm:gnm_mixture}): M\"obius coupling leaves the percolation threshold in the mean degree at $c = 1$, changes the relation between the coefficients and the edge density, and modulates the degree variance through the variance of the edge count. Motif-specific effects such as triangle catalysis (Theorem~\ref{thm:triangle_catalysis}) require the vertex-induced symmetry, where an attractive triangle coefficient $\mu_{K_3} < 0$ multiplies the odds of each triangle-closing edge by $e^{|\mu_{K_3}|}$. The experiments of Section~\ref{sec:computational_mechanics} add a caution: with unscaled triangle coefficients the sparse, clustered states are only metastable, so motif effects at sparse densities depend on how the coefficients are scaled with $n$.

\subsection{Future Research Horizons}
Several promising directions emerge from this foundational framework:
\begin{itemize}
    \item \textbf{Extension to Hypergraphs and Simplicial Complexes:} Generalizing $k$-order M\"obius expansions from the edge space of a graph to hyperedges and simplicial complexes, to model multi-body interactions in biological and physical systems.
    \item \textbf{Inhomogeneous and Community-Structured Coupling:} Relaxing global $S_n$-orbit invariance to localized or block-structured symmetry groups ($S_{n_1} \times S_{n_2}$), enabling the analysis of community-structured, spatial, or directed network games.
    \item \textbf{Rigorous MCMC Mixing Bounds:} Establishing explicit spectral gap lower bounds and rapid mixing times for single-edge flip Metropolis-Hastings chains operating within the strictly convex free energy regime $\nabla^2 \Phi(\mathbf{x}) \succ 0$.
\end{itemize}

%   SECTION 10
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\appendix
\section{Appendix: Open Questions}
\label{sec:appendix_conjectures}

This appendix records two open questions that the results of Sections~\ref{sec:phase_transitions} and~\ref{sec:computational_mechanics} leave.

\subsection{A.1: Complexity of the Partition Function}
Under either symmetry the Shapley value is the closed form $f(E^*)/m$ (Corollary~\ref{cor:shapley_symmetric}), so its computation poses no complexity question. For edge-exchangeable models the partition function is also easy: $Z_f$ is a single sum of $m+1$ terms (Theorem~\ref{thm:gnm_mixture}). The open problem is the vertex-invariant case.

\begin{conjecture}[Partition Function of Vertex-Invariant Models]
\label{conj:computational_barrier}
For fixed $k \ge 3$, computing $Z_f$, or the edge marginal $\mathbb{P}_f(e \in S)$, exactly for $G_{\text{induced}}$-invariant $k$-order random graphs with rational coefficients is $\#\mathrm{P}$-hard. In the weak-coupling regime of Theorem~\ref{thm:mean_field_convexity}, both admit fully polynomial randomized approximation schemes.
\end{conjecture}

A natural route to the first part is a reduction from subgraph counting, since $Z_f$ is a generating function for the joint counts of all graphs with at most $k$ edges. The second part is suggested by rapid mixing of Glauber dynamics for weakly coupled exponential random graph models \cite{bhamidi2011}.

\subsection{A.2: Discontinuous Percolation}
For edge-exchangeable models the question of an explosive giant component is settled. By Corollary~\ref{prop:shifted_percolation}, whenever the mean degree concentrates, $|C_{\max}|/n$ is the continuous function $\beta(c)$. The only discontinuity is the density jump of Proposition~\ref{prop:edge_density} for $\hat{\mu}_2 < -4$, which occurs between dense states that both contain a giant component of size $(1 - o(1))n$. A sparse attractive coupling of order $1/n$ is degenerate (Section~\ref{sec:branching_process}). This is consistent with the theorem that Achlioptas-type explosive percolation processes have a continuous transition \cite{riordan2011}.

\begin{conjecture}[Continuity of the Giant Component]
\label{conj:explosive_percolation}
Let $f_{n,t}$, $t \in I$ an interval, be $G_{\text{induced}}$-invariant $k$-order set functions whose coefficients depend continuously on $t$, and suppose that under $\mathbb{P}_{f_{n,t}}$ the mean degree and the density of each orbit graph converge in probability, as $n \to \infty$, to limits that are continuous in $t$. Then $|C_{\max}|/n$ converges in probability to a limit that is continuous in $t$.
\end{conjecture}

The metastable sparse states of the triangle model in Section~\ref{sec:computational_mechanics} show that such sequences need not exist for every choice of coefficients; the conjecture concerns those that do.

\section*{Code and Data Availability}
{\sloppy All scripts, their outputs and the Lean formalization are archived on Zenodo (DOI \texttt{10.5281/zenodo.25101146}). They are also available on GitHub: the scripts in \texttt{github.com/\allowbreak janroxy/\allowbreak k-order-\allowbreak random-\allowbreak graph} (folder \texttt{code/paper-1}) and the Lean development in \texttt{github.com/\allowbreak janroxy/\allowbreak k-order-\allowbreak random-\allowbreak graphs-\allowbreak lean}. The paper is licensed under CC BY 4.0, and the code and Lean files under the Apache License 2.0.\par}

\section*{Acknowledgments and AI-use declaration}
{\sloppy Claude (Anthropic) is gratefully acknowledged for its role as a mathematical interlocutor throughout the investigation, and for assistance in mathematical exploration, the development and critical examination of candidate proofs, the Lean formalization of the exact finite results (Section~\ref{sec:certified}), computation and writing. The author originated the research idea, directed the investigation, critically assessed its successive developments and determined which investigative paths to pursue. The author retains full responsibility for the scientific content of the work and for any remaining errors. The Lean proofs are checked mechanically against statements approved by the author; neither this verification nor internal proof audits constitute independent human peer review.\par}

The investigation and preparation of this manuscript used substantial generative AI assistance, including AI-generated draft text, mathematical derivations, proof auditing, formal proofs and bibliographical searches. No AI system is listed as an author.
% AI-assistance declaration approved by the author. Publish the Zenodo dataset before public dissemination of this manuscript.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%    THE BIBLIOGRAPHY
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\bibliographystyle{plain}
\bibliography{references}
\end{document}